\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=6.75in,paperheight=9.5in,inner=.82in,outer=.78in,top=.83in,bottom=.87in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\PP}{\mathbb P}
\renewcommand{\AA}{\mathbb A}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\M}{\overline{\mathcal M}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Br}{\operatorname{Br}}

\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\vdim}{\operatorname{vdim}}

\newcommand{\cE}{\mathcal E}

\newcommand{\cL}{\mathcal L}
\hypersetup{pdftitle={Every projective scheme over an infinite field is the scheme of lines on a smooth hypersurface},pdfauthor={David Ganz}}
\title{Every projective scheme over an infinite field is the scheme of lines on a smooth hypersurface}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $W$ be a projective scheme over an infinite field. We construct a smooth hypersurface whose full scheme of lines is $W$ and whose universal line is $W\times\PP^1$. In a fixed ambient space its degree can be arbitrarily large. Over $\QQ$, every embedded projective scheme lies in a smooth hypersurface with the same genus-zero stable-map stacks in degrees $1,\ldots,D$, for any prescribed $D$ and any number of marks. Two-point evaluation for conics then realizes any projective family over a projective base, including its nonreduced fibres, on one smooth hypersurface.

On one fixed hypersurface, line-chain connectivity of specified rational marks is computably enumerable complete, even after field extension. On another, every nonzero rational parameter admits a smooth marked conic, yet at $2^n$ its least logarithmic coefficient height grows as $4^n$. For smooth hypersurfaces supplied with a rational point, existence of a rational line is computably equivalent to Hilbert's tenth problem over $\QQ$.
\end{abstract}
\clearpage
\tableofcontents
\section{Lines, marked conics, and their parameter schemes}\label{s:intro}
A smooth cubic surface has a finite scheme of lines, and a smooth cubic fourfold has a four-dimensional one. How much of the geometry of a scheme of lines is forced by smoothness of the hypersurface? If the degree and ambient dimension are allowed to vary, every projective scheme over $\QQ$ occurs. The line-scheme argument also works over any infinite field. In Theorem~\ref{t:fano} the lines are pairwise disjoint at distinct geometric parameters. Their union with its incidence scheme structure is simply $W\times\PP^1$. What requires proof is that smoothing the ambient equation introduces neither additional lines nor infinitesimal directions at the given ones. Section~\ref{s:fano} gives a direct proof on the Grassmannian, independent of stable-map stacks.

Let $p$ and $q$ be distinct points of a projective variety. There is exactly one line in the ambient projective space through $p$ and $q$. For a conic a parameter remains. Its span is a plane containing the line $\overline{pq}$, and the set of such planes is itself a projective space. Our construction uses the whole of this parameter space. Equations in the direction of the plane impose the prescribed scheme structure. A separate equation selects exactly one conic in each plane. The separation of these two roles is what makes the construction work over rings with nilpotents.

\begin{theorem}[Evaluation universality]\label{t:main}
Let $W$ be any projective scheme over $\QQ$. There exist a smooth projective geometrically integral variety $Y/\QQ$, a very ample divisor $H$, and distinct rational points $p,q\in Y$ such that
\[
 W \ \simeq\ \M_{0,2}(Y,2) \times_{Y\times Y} (p,q).
\]
Degree is measured by $H$. The right side denotes a stack fibre and is represented by the scheme on the left. Every geometric map in it is a closed immersion. One may take the target to be a hypersurface of any sufficiently large degree in a fixed ordinary projective space, with its hyperplane polarization. It has ample canonical bundle and trivial geometric fundamental group. For any specified integer $J$, the construction can arrange that the virtual dimension in the conic class with two markings is less than $-J$.
\end{theorem}

In particular $W$ may be empty, disconnected, everywhere nonreduced, of mixed dimension, or geometrically integral without a rational point. If it consists of one rational point of length $d$, the evaluation problem has one geometric solution and its full local ring has length $d$. If it is a smooth surface, that surface, with its intrinsic arithmetic, parametrizes all solutions. The target depends on the prescribed scheme. A family specified before the construction, on the other hand, requires just one target for all its fibres.

\begin{theorem}[Relative form]\label{t:relative}
Let $B$ be a product of projective spaces over $\QQ$, possibly a point, and let $W\subset B\times\PP^m$ be a closed subscheme. Fix a quadratic form $Q$ on the $m+1$ direction coordinates. There exist a smooth projective geometrically integral polarized target $Y$ and disjoint sections $p,q:B\to Y$ of a projection $Y\to B$ for which the square
\[
\begin{array}{ccc}
W &\longrightarrow& \M_{0,2}(Y,2)\\
\downarrow &&\downarrow\,\ev_{1,2}\\
B &\xrightarrow{\ (p,q)\ }&Y\times Y
\end{array}
\]
is cartesian. The smooth-domain open corresponds to $W\setminus V(Q)$. On a direction chart the node has equation $xy=Q(b)$, where $b$ is the local representative of the direction. In particular the scheme of parameters over which the node persists, with its smoothing parameter set equal to zero, is cut out by $Q|_W$. No regularity assumption on $W\to B$ is required.
\end{theorem}

The sections in this statement parametrize both endpoints with the same label. For example $a\in\QQ$ gives the ordered pair $(p(a),q(a))$. No claim about pairs with independently chosen labels is needed. The parameter $Q$ can be zero. It can also be the sum of the squares of all coordinates. In the second case every rational point of the entire proper fibre gives a smooth split conic. The possible geometric boundary is still present after extending scalars. This observation is particularly helpful when an arithmetic witness has first been compactified.

\paragraph{Why one smooth hypersurface suffices for a moving family.}
For any $S\subset\PP^m$ and any $D\ge1$ we construct a linear enlargement of the ambient space and a smooth hypersurface $H$ containing $S$ with
\[
            \M_{0,n}(S,e)=\M_{0,n}(H,e)
                    \qquad(1\le e\le D,\ n\ge0)
\]
as substacks of maps to the enlarged projective space. This is Theorem~\ref{t:stacks}. Restricting each defining polynomial of $S$ along the universal curve produces a list of coefficient equations. Their ideal can be tested by its one-dimensional quotients in each fibre. On every such quotient, multiplying one detected equation by forms of degree $k$ produces at least $k+1$ independent restrictions along a nonconstant component. The space of quotient tests has a fixed dimension; eventually a single general equation passes them all. This shows equality of ideals, even where containment has a nonreduced structure. Applying this theorem to the conic family gives Theorem~\ref{t:moving} on a single hypersurface in ordinary projective space. The product version additionally supplies a projection of the ambient target to the parameter space.

\paragraph{Quantitative consequence.}
Write $h(a)=\log\max(|A|,B)$ for $a=A/B$ in lowest terms with $B>0$. For a parametrized conic we take the logarithm of the maximum absolute coefficient of a primitive integral tuple of binary quadrics in the fixed embedding. The minimum runs over all parametrizations carrying the two standard marks to the prescribed endpoints, and over all the conics in the fibre. There is a fixed target and a fixed pair of rationally parametrized endpoints for which this minimum satisfies
\[
  1+ h_{\min}(a)\ \asymp\
  1+h(a)+4^{\max(0,v_2(a))},\qquad a\in\QQ^\times .
\]
Thus one may decide existence on this family by always answering yes. Writing down any explicit solution for the input $2^n$ still takes exponentially many bits in $n$. The arithmetic behind the lower bound comes from a rank-one elliptic curve. The geometric point requiring care is that compactification could introduce an inexpensive witness on the boundary. We give a height-controlled projective compactification that excludes such rational witnesses.

\paragraph{A consequence for line chains.}
For every fixed step-degree bound $D\ge1$ there is a smooth hypersurface on which the word problem of a fixed finitely presented group is exactly connectivity of rational marks by lines. Every positive input has a chain of rational lines. A negative input has no chain even after arbitrary characteristic-zero field extension with all steps allowed degree up to $D$. Nevertheless the marked points connect after every good finite reduction. The construction in Section~\ref{s:lines} uses an action on a product of elliptic curves and the preservation of ordinary stable maps; it uses no Diophantine definability hypothesis.

\paragraph{Relation to earlier work.}
The bilinear reduction for Manin's map-extension problem encodes computation in solutions of fixed pairings \cite{Ganz1}. The subsequent rational-chain construction encodes computation in marked incidence on a smooth projective target \cite{Ganz2}. That paper already treats a single embedded conic in a graph construction, rational points of coarse spaces in prescribed degrees, and local points surviving descent. The present theorem prescribes the functor of families of maps, hence also their automorphisms and all infinitesimal deformations. Points of a projective scheme over all fields cannot by themselves determine that functor. The one-point example of length $d$ illustrates exactly what information is gained.

A closely related geometric question asks about the general evaluation fibre on a general complete intersection. Pan studies such fibres of conics and their equations \cite{Pan}. Here we design the complete intersection and specify two special points. The direction of the plane is common to the two questions. Vakil's universality results concern singularity types in several moduli problems, up to smooth equivalence \cite{Vakil}. Reineke realizes projective varieties as quiver Grassmannians \cite{Reineke}. The isomorphism in Theorem~\ref{t:main} specifies the whole fibre of a different moduli functor. In particular it makes arithmetic base change available without having to choose a smooth equivalence of singularity germs.

\paragraph{Structure of the proofs.}
The line-scheme proof only requires binary forms on the Grassmannian. For marked conics we construct the conic and its inverse over an arbitrary base. The coefficient calculation explains why adding ambient directions to smooth the target adds no infinitesimal marked maps. The hypersurface proof prescribes finite jets at the marks and uses their coefficients to recover the complete direction ideal. A simultaneous construction also excludes rational curves of any preassigned bounded degree outside the prescribed spatial schemes. The arithmetic part treats witnesses of finite degree, global points, local points, and height separately. The equations in the height calculation are given with the direction of each inequality so that both the existence and the lower bound can be checked independently.

\section{The full scheme of lines}\label{s:fano}
For a closed subscheme $X\subset\PP^n$ write $F_j(X)$ for its Fano scheme of projective $j$-planes. A $T$-point is a rank-$(j+1)$ subbundle of the ambient trivial vector bundle with locally free quotient such that the corresponding plane bundle is a closed subscheme of $X_T$. In particular $F_1(X)$ counts unparameterized lines. We begin with a proof of the headline theorem using only the ordinary Grassmannian, a rank estimate for binary forms and smoothness of a linear system. The more general argument for stable maps, including multiple covers, is in Section~\ref{s:bounded}.

\begin{theorem}[Full line scheme]\label{t:fano}
Let $W$ be projective over an infinite field $K$ and $L$ a very ample line bundle defining a chosen embedding. For each integer $a\ge2$ one can choose a projective space $\PP^N_K$ such that for every sufficiently large $d$ it contains a smooth hypersurface $H_d$ with
\[
               F_1(H_d)\simeq W,\qquad
               \mathcal U_1(H_d)\simeq W\times\PP^1 .
\]
The evaluation of the universal line is a closed immersion, and its hyperplane bundle is $L^a\boxtimes\OO(1)$. The Pl\"ucker polarization on $F_1(H_d)$ is $L^{2a}$. All identifications are scheme-theoretic and defined over $K$. For $K=\QQ$ the hypersurface can have ample canonical bundle, geometric Picard group $\ZZ$ and trivial geometric fundamental group.
\end{theorem}

\subsection{A projective scheme with just the desired lines}
Embed $S=W\times\PP^1$ into a projective space by the chosen embedding of $W$, its $a$th Veronese, and the Segre product with the standard line. On a geometric line contained in $S$, the degree of the hyperplane bundle is
\[
                        1=a\,e_W+e_1 ,
\]
where $e_W$ is the degree of the projection measured by $L$, and $e_1$ the degree of the projection to $\PP^1$. Both are nonnegative. Thus $e_W=0$ and $e_1=1$. The projection to $W$ is constant, as seen after its given embedding, and the degree-one projection identifies the line with the second factor.

This computation works for the full functor of lines. Let $D=\PP_T(U)$ be a line family in $S_T$. The projection to $W$ is constant on each geometric fibre of $D\to T$. Locally on $T$ there is a section of this projective bundle. Its marked value lies locally in an affine chart of the ambient projective space of $W$. Every point of $D$ then maps into that chart. Since $\pi_*\OO_D=\OO_T$ universally, the projection is given there by functions from $T$. Its factorization through $W$ descends via the local section, and these morphisms glue uniquely. Thus $D$ is a closed subscheme of $\{w\}\times_T\PP^1_T$ for a uniquely determined $w:T\to W$, where the braces indicate the graph of the section. Its geometric fibres are entire projective lines. Flatness over $T$ on both sides and Nakayama's lemma on the kernel ideal give equality of these families. Conversely each such $w$ gives this very line bundle inside the Segre space. Hence $F_1(S)=W$ with universal line $W\times\PP^1$. In Grassmannian coordinates the tautological rank-two bundle is $(L^{-a})^{\oplus2}$ on $W$, using the tautological line of its Veronese image tensored with the two fixed line coordinates. The determinant of its dual is $L^{2a}$.

\subsection{Making one smooth equation have exactly the same line scheme}
Linearly include the ambient of $S$ in a larger $\PP^N$ with $r>\dim S$ new coordinates and $N\ge5$. Work on the Grassmannian $G=\mathrm{Gr}(2,N+1)$ with tautological bundle $U$. A degree-$b$ form restricts along the universal line to a section of $\mathrm{Sym}^b U^\vee$. Its coefficient ideal in any local frame cuts out the scheme of lines on the hypersurface it defines. This assertion holds on test rings because a binary form is the zero section precisely when all its coefficients are zero.

Take finitely many forms $G_i$ of common degree $\ell$ generating the ideal sheaf of $S$ in $\PP^N$, and let $I\subset\OO_G$ be the ideal generated by their restricted coefficients. By the same test-ring argument it defines exactly $F_1(S)$ inside $G$. A new form $h$ vanishing on $S$ has restricted coefficients in $I$: they vanish on the universal line after base change to $\OO_G/I$. We seek a single $h$ whose coefficients generate $I$ as an ideal. At each geometric $x\in G$, generators suffice if and only if their images span $I_x/m_x I_x$, with $m_x$ the maximal ideal at the point after scalar extension. This is Nakayama's lemma. Equivalently no one-dimensional quotient of that vector space may kill all the coefficients. These quotients belong to the finite-dimensional projective scheme $P=\Proj_G(\operatorname{Sym} I)$ over $G$.

Fix such a quotient functional. Applied coefficientwise to a suitable $G_i$ it yields a nonzero binary form $u$ of degree $\ell$ at $x$. Otherwise that functional would vanish on the generators of $I$. For $k\ge0$ consider the full space of forms of degree $\ell+k$ vanishing on $S$, which contains the products $G_i g$ with $g$ any ambient form of degree $k$. On the selected coefficient quotient the products give the multiples of $u$ by all binary forms of degree $k$, since ambient forms restrict surjectively to a line. To verify the product rule, expand in any local frame for $U$: the coefficients of a product are sums of products of coefficients. When a factor is in $I$, applying the quotient functional reduces the coefficients of the other factor modulo $m_x$. Multiplication by $u$ is injective in the polynomial ring in two variables over the residue field. The resulting linear map on ambient parameters has rank at least $k+1$.

The incidence where the functional kills all coefficients of $h$ is closed over $P$ and has codimension at least $k+1$ in the parameter space at each geometric quotient. For $k\ge\dim P$ its projection lies in a proper closed subset after taking closure. If $P$ is empty the generation condition already holds. A general rational $h$ of that degree consequently defines exactly $F_1(S)$ as its line scheme. This argument includes functional tests at lines not lying in $S$, where $I$ is locally the unit ideal. It also includes all tests on $F_1(S)$, even when its defining ideal contains equations vanishing to large order.

It remains to choose such an $h$ defining a smooth hypersurface. Along $S$, if $U_1',\ldots,U_r'$ are the added coordinate variables, varying $U_i' L_0^{d-1}$ for a nonvanishing linear coordinate $L_0$ at the point allows arbitrary normal derivatives in $r$ directions. Singularity there costs at least $r$ independent conditions; allowing the point to move in $S$ still gives smaller dimension than the parameter space. Outside $S$ a nonzero $G_i$ times all forms of degree $k\ge1$ spans the full first jets at the point. Vanishing of the value and all first derivatives costs $N+1$ conditions. These two incidences remove proper closed subsets after closure. Intersect the remaining open with the one for line-scheme equality. It has rational points. The universal line over the resulting $F_1(H_d)$ is the restriction of the Grassmannian universal incidence, hence coincides with the displayed closed family in $S$. Adjunction gives $K_{H_d}=\OO(d-N-1)|_{H_d}$, and weak Lefschetz with $N\ge5$ gives the geometric invariants. The empty $W$ is included by taking $S$ empty and imposing only the off-$S$ incidence bounds.

For clarity, the genericity argument in Theorem~\ref{t:fano} produces a hypersurface over the original infinite field. The rank tests and jet incidences can be formed over the given field and tested after algebraic closure. The closures of the bad images are then proper closed subsets defined over that field. Over an infinite field a nonempty affine open has a rational point. Smoothness is geometric by the same argument. The fundamental group assertion used elsewhere in the paper is applied over $\QQ$.

For a check on the dimension range, the expected dimension of $F_1(H_d)$ is $2N-2-(d+1)=2N-d-3$. We may choose it arbitrarily negative while keeping the actual parameter scheme $W$ fixed. Recent work of Yu bounds the dimension of integral families of lines on smooth hypersurfaces and, in the low-degree range, proves expected-dimension results \cite{Yu}. Our construction permits $N$ to depend on the initial embedding of $W$ and then takes $d$ large compared with $N$. In the range $d\ge N+1$ the bound $\dim F_1(H_d)\le N-3$ is consistent with the extra normal coordinates used here. The proof concerns a special hypersurface within a linear system containing the prescribed ruled scheme. A general hypersurface among all equations of that degree would usually have no lines.

\subsection{Linear spaces of any prescribed dimension}
There is a related consequence which does not require a new incidence estimate on every higher Grassmannian. Suppose $S\subset H$ are projective schemes and the inclusions in a common projective space identify $F_1(S)$ with $F_1(H)$. Then $F_j(S)=F_j(H)$ for every $j\ge1$. To see this on a test scheme, take a relative $j$-plane in $H_T$. Every relative line in it factors through $S$ by the equality of line functors. In particular this holds for the universal such line over its relative Grassmannian. The universal pointed line maps smoothly and surjectively onto the relative $j$-plane: over a fixed point the possible lines through it form a $\PP^{j-1}$, compatibly with local trivialization of the plane. The ideal of $S$ pulls back to zero under this faithfully flat covering of the plane, so it vanishes on the plane itself. This proves factorization over $T$ and proves equality of the representing schemes.

Apply this observation with $S=W\times\PP^r$ embedded by $L^a\boxtimes\OO(1)$, $a\ge2$, and use the line-preservation part of the preceding proof, which applies to every projective $S$. Its $j$-plane functor for $1\le j\le r$ is
\[
                     W\times\mathrm{Gr}(j+1,r+1).
\]
Indeed the projection of any such plane to $W$ is constant on every geometric line in it by the degree computation, hence on the whole geometric plane. In families the projective-bundle descent used above again makes it constant relative to the base. Inside the recovered $\PP^r_T$ the projection of the original plane is a relative linear subspace: the fibrewise factor embedding of $\PP^r$ in the Segre space is a linear subspace with tautological bundle the constant rank-$(r+1)$ bundle tensored by the line pulled back from $W$. Its relative Grassmannian is thus the ordinary Grassmannian over $T$. This also proves that there are no planes of dimension greater than $r$. We obtain, simultaneously on one $H$,
\[
   F_r(H)=W,\qquad F_j(H)=W\times\mathrm{Gr}(j+1,r+1)
                \quad(1\le j\le r).
\]
In particular each $W$ is the full scheme of maximal projective $r$-planes on a smooth hypersurface for every prescribed $r$. The fact that the universal line in Theorem~\ref{t:fano} is a product gives a stronger conclusion for $r=1$ than a bijection of field-valued points.

\section{Stable maps with two fixed marked images}\label{s:stable}
We work first over a field $k$ of characteristic zero. A family with base $T$ consists of a proper flat family $\pi:C\to T$ of connected nodal curves of arithmetic genus zero, two disjoint sections of the smooth locus, and a morphism $f:C\to Y$. Each contracted geometric component must have at least three special points, counting nodes and marks. Isomorphisms commute with $f$ and preserve the labelled sections. On a geometric fibre the dual graph is a tree. The degree is the sum of degrees of the pullback of $H$ on the components. This is the ordinary unparameterized stable-map functor \cite{FP,AV}.

Fix coordinates $[X:Y:Z_0:\cdots:Z_m]$ on $\PP^{m+2}$. In formulas involving these coordinates the letter $Y$ in a monomial means the second coordinate. Write
\[
 p=[1:0:0:\cdots:0],\qquad q=[0:1:0:\cdots:0].
\]
The line joining them will be denoted by $\ell$. Let $V$ be the coordinate vector space with these projective coordinates and let $V_0$ be the two-dimensional linear span corresponding to $\ell$. The convention for $\PP(V)$ in this proof is that its points are lines in $V$.

\begin{lemma}[The two positive-degree cases]\label{l:positive}
Suppose a projective subscheme $S\subset\PP(V)$ contains $p,q$ and does not contain $\ell$ over the algebraic closure. A geometric stable map of degree two to $S$ with these marked images has no contracted components. Its image is a smooth plane conic or two distinct intersecting lines. In both cases the morphism from the domain to its image is an isomorphism.
\end{lemma}
\begin{proof}
There are either one or two positive-degree components. Take a maximal connected subtree of contracted components, with $v\ge1$ vertices. Let $a$ be its number of attaching edges to positive components, and $b$ the number of marks on it. All its points map to the same point, so $b\le1$. The sum over its vertices of the numbers of special points is $2(v-1)+a+b$. Stability gives $v+2\le a+b$. The ambient graph is a tree, so different attaching edges lead to different adjacent positive components. In particular $a\le2$. The only possibility is $v=1$, $a=2$, $b=1$.

In that case the two positive components have degree one, and their images both contain the marked image on the contracted vertex. The other mark must lie on a positive component. Indeed a second contracted subtree would also have to connect the same pair of components, creating a cycle. The positive component containing the other mark would therefore map to a line containing $p$ and $q$, contrary to the hypothesis. This proves the assertion about contracted components, including the case of a tail carrying both marks, since it would identify their images.

On a single component the map is obtained from a basepoint-free subspace of $H^0(\PP^1,\OO(2))$. A pencil gives a double cover of a line through both marks and is excluded. A three-dimensional subspace is the whole space and gives the quadratic Veronese embedding in its span. In the two-component case each component maps isomorphically to a line. Their intersection contains the image of the joining node. If the two lines coincided, that line would again contain both marks. Two distinct meeting lines intersect at a single reduced point. Their union glues two projective lines along this point, just as the source glues the two components along the node. These identifications give an inverse on each component and the inverses agree on the intersection. Equivalently, at the node the completed local ring of each union is $k[[s,t]]/(st)$.
\end{proof}

\begin{lemma}[Relative immersion]\label{l:imm}
If $f:C\to\PP(V)_T$ in a family as above is a closed immersion on every geometric fibre over $T$, it is a closed immersion.
\end{lemma}
\begin{proof}
The map is proper because $C$ is proper over $T$ and the target is separated over $T$. It is quasi-finite by the fibre criterion, hence finite. Over an affine open of the projective bundle it is described by a finite algebra. The cokernel of the unit homomorphism from the structure sheaf to that algebra is a finite module. Its tensor product with the residue field of every point of $T$ vanishes, since finite pushforward commutes with base change and a closed immersion gives a quotient ring. Localizing at a point of the target and applying Nakayama to the ideal of its base point shows that the cokernel is zero there. Thus the unit is surjective. The relative claim follows, including over a base with nilpotents.
\end{proof}

We record how to recover the ambient plane. On a smooth conic $D$ the restricted hyperplane bundle has three sections and vanishing first cohomology. For two meeting lines use the exact normalization sequence
\[
 0\longrightarrow \OO_D(1)\longrightarrow
 \OO_{L_1}(1)\oplus\OO_{L_2}(1)\longrightarrow k_{\rm node}
 \longrightarrow0 .
\]
The last map subtracts the two values. It is surjective on sections. Thus the same dimensions hold, and the restrictions of linear forms on the plane span all three sections. Restriction of ambient linear forms is also surjective.

\begin{proposition}[Relative span]\label{p:span}
For a family of the conics in Lemma~\ref{l:positive}, the plane is a rank-three vector subbundle of $V\otimes\OO_T$. It contains $V_0\otimes\OO_T$. Its quotient by that fixed rank-two subbundle determines a map
\[
 b:T\longrightarrow\PP(V/V_0).
\]
Formation of the plane and of $b$ commutes with every change of base.
\end{proposition}
\begin{proof}
Put $\cL=f^*\OO(1)$. Cohomology and base change for the proper flat curve gives a rank-three locally free sheaf $\pi_*\cL$ with formation commuting with base change and $R^1\pi_*\cL=0$. One can verify this using a locally free complex computing relative cohomology. Surjectivity of the last differential on fibres permits splitting off its target locally. The remaining kernel in degree zero is locally free of the stated rank. The map $V^\vee\otimes\OO_T\to\pi_*\cL$ is a surjection by Nakayama. Its dual gives the required subbundle $U$, and all sections in the kernel vanish along $f$. Thus $C$ lies in $\PP(U)$ as a closed subscheme.

Each of the marked sections maps to the corresponding constant axis, also over a nonreduced base. Consequently every linear equation of the plane vanishes identically on the two axes. This proves the inclusion of $V_0$, as a sheaf inclusion after pullback to $T$. The quotient $U/V_0$ is a line subbundle of the trivial bundle $(V/V_0)_T$ with locally free cokernel, because the quotient by $U$ is locally free. This is precisely the functor of $\PP(V/V_0)$. All the maps used here are canonical evaluation, dualization of locally split sequences, or maps with the asserted base-change property.
\end{proof}

\section{Equations for the whole evaluation fibre}\label{s:equations}
Let $W\subset B\times\PP^m$ be as in Theorem~\ref{t:relative}. Choose multihomogeneous equations $F_i(a,Z)$ generating its ideal sheaf on this product, with positive $Z$-degrees. Such equations exist: twist by a sufficiently positive exterior product of hyperplane bundles, generate the twisted ideal by global sections, and write these sections as multihomogeneous polynomials. Alternatively a base-only generator can be multiplied by all $Z_j$, which generate the unit ideal on projective direction charts. We use equality of ideal sheaves, not only equality of geometric zero sets.

Form the projective subscheme $S\subset B\times\PP(V)$ with equations
\begin{equation}\label{eq:slice}
 XY=Q(Z),\qquad F_i(a,Z)=0\quad\hbox{for all }i .
\end{equation}
All axes belong to $S$ over the entire base. The polynomial $XY$ on $\ell$ is nonzero over every residue field, so $\ell$ never lies in the slice. The equations along the axes can have large multiplicity. Nothing in the construction requires this slice to be reduced or to have constant dimension.

\subsection{Building the universal family}
On $W$ let $L\subset (V/V_0)_W$ be the tautological line. The coordinate splitting of $V$ gives a plane bundle $\PP(V_0\oplus L)$. Locally choose a generator $b$ of $L$, and use coordinates $[X:Y:T]$ on this plane, with $Z=bT$. In this chart put
\begin{equation}\label{eq:universal}
 XY=Q(b)T^2 .
\end{equation}
On changing $b$ to $cb$ with $c$ invertible, $T$ changes to $T/c$. Thus \eqref{eq:universal} defines a global closed subscheme of the plane bundle, with the two axes as sections. In each degree its homogeneous coordinate ring has a free basis consisting of monomials avoiding $XY$. Indeed replacing $XY$ by $Q(b)T^2$ terminates. For uniqueness, order the monomials lexicographically with $X$ first and $Y$ second. The leading monomial of the relation is $XY$ with coefficient one. Division by this monic relation works over any coefficient ring. This gives flatness and the Hilbert polynomial $2s+1$ for a plane conic. On the standard affine charts the same conclusion follows by writing $X=1$ or $Y=1$ and eliminating a coordinate, or $T=1$ and taking the free basis $1,X,X^2,\ldots,Y,Y^2,\ldots$.

On a geometric fibre with $Q(b)\ne0$ the quadratic form in three variables is nonsingular. If $Q(b)=0$ the fibre consists of $X=0$ and $Y=0$ and the node is $[0:0:1]$. The two sections are smooth points in either case, as the derivative with respect to the other axis coordinate equals one in its own affine chart. Substitution in $F_i$ multiplies $F_i(a,b)$ by a power of $T$, hence gives zero on the family. We have obtained an embedded stable-map family to $S$ from every $W$-point of every test scheme.

\subsection{Reading back the equations}
Conversely take a family of maps into the slice over a map $a:T'\to B$, with the prescribed evaluations and spatial degree two. Lemma~\ref{l:positive} applies to each geometric fibre, and Lemma~\ref{l:imm} and Proposition~\ref{p:span} give a closed family in the plane determined by a direction $b:T'\to\PP^m$. Work on an open where $b_j=1$. Inside that plane the map satisfies \eqref{eq:universal}. Denote the resulting standard conic family by $D$; we have a closed immersion $C\hookrightarrow D$ over $T'$. We claim this is equality. Both families are flat of finite presentation, and on geometric fibres the inclusion is equality by Lemma~\ref{l:positive} and the Hilbert polynomial. In
\[
 0\longrightarrow I\longrightarrow\OO_D\longrightarrow\OO_C\longrightarrow0
\]
flatness of $\OO_C$ over the base gives left exactness on tensoring with a base residue field. Hence $I$ vanishes on each fibre and vanishes by Nakayama. It suffices to give this argument for locally noetherian test bases. The same conclusion for arbitrary bases follows by the finite presentation of the families, maps and equations and noetherian approximation; alternatively the ideal here is locally of finite type by finite presentation of the immersion. This use of flatness excludes a nilpotent thickening invisible on fibres.

There is a section of $D$ in this chart with $X=T=1$, $Y=Q(b)$ and $Z=b$. Restricting each equation $F_i$ to this section gives $F_i(a,b)=0$ in the base ring. Thus $(a,b)$ factors through $W$ as a morphism of schemes. No reduction of $T'$ has been taken. This evaluation at a section avoids cancelling a potentially nonregular element of the base. It is the step which would be lost in a classification by geometric points.

The plane recovered from the conic built from $b$ is its original plane by the surjection onto the three hyperplane sections. Conversely the recovered direction reconstructs the original map, since the two closed families in that plane agree. The marked sections agree as well: each is the unique lift of its fixed image through a closed immersion. An automorphism commuting with a closed immersion is the identity over its base, including for infinitesimal automorphisms. These constructions are inverse on objects and morphisms. They prove the cartesian assertion for the spatial functor.

\subsection{The discriminant with its multiplicity}
Near the singular point of \eqref{eq:universal} we have $T=1$ and the ring $R[x,y]/(xy-c)$, with $c=Q(b)$. Its module of relative differentials has presentation with relation $y\,dx+x\,dy=0$. The relative singular subscheme is cut out by $(x,y)$, hence is $\Spec(R/(c))$. Its projection to the base is a closed immersion. This gives a scheme-theoretic meaning to the boundary divisor even when $c$ is a zero divisor and the word divisor in the Cartier sense would be inappropriate. For $Q=Z_0^2$ the boundary ideal on a chart is $(b_0^2)$, whose radical can be smaller as information about contact. For $Q=Z_0Z_1$ at a point with $b_1$ a unit, the boundary has equation $b_0=0$ up to a unit. The two choices need not give the same first-order smoothing at a point of $b_0=0$.

\begin{example}[A visible nilpotent]
Let $W$ be the closed subscheme $z^d=0$ in the affine chart $[1:z]$ of $\PP^1$, with $d\ge2$. It is already projective, defined by $Z_1^d=0$. Use $Q=Z_0^2$. Over $R=k[\epsilon]/(\epsilon^2)$ the directions $[1:\lambda\epsilon]$, $\lambda\in k$, yield distinct families of smooth conics. Their equations in spatial coordinates include $Z_1=\lambda\epsilon Z_0$. The inverse construction reads that coefficient by taking $Z_0=T=1$. Over $k[t]/(t^r)$ the choice $z=t$ is a point exactly when $r\le d$. Thus the fibre remembers the first integer at which this particular lift fails. Its unique field-valued point would be identical for every $d$.
\end{example}

\section{One equation in ordinary projective space}\label{s:hypersurface}
We strengthen the absolute theorem. The target in this section is a hypersurface, its degree for curves is the ordinary hyperplane degree, and there are no weighted projective factors to keep a conic inside the spatial slice. Instead we prescribe Taylor coefficients of the defining equation at the two marks. The first two orders recover the conic inside its plane. All the equations for the direction can then be recovered as separate coefficients of the restriction of the hypersurface to that conic.

\begin{theorem}[Hypersurface realization]\label{t:hyp}
Let $W\subset\PP^m_\QQ$ be any closed subscheme, and let $Q$ be any quadratic form on its homogeneous coordinates. There is an $N$ and, for every sufficiently large $d$, a smooth degree-$d$ hypersurface $H_d\subset\PP^N_\QQ$ with distinct rational points $p,q$ such that the entire two-point evaluation fibre of hyperplane degree two is isomorphic to $W$. Its universal domain over a direction chart is $XY=Q(b)T^2$ with the axis marks. One may take $N\ge5$ independent of $d$. The hypersurface has geometric Picard group generated by its hyperplane section, trivial geometric fundamental group, and ample canonical bundle. Its genus-zero two-marked virtual dimension in degree two tends to minus infinity as $d\to\infty$.
\end{theorem}

\subsection{Giving each equation its own coefficient}
Embed the original spatial space $\PP^{m+2}$ in $\PP^N$ by adjoining $r$ new coordinates, collectively $U$. Write $Z'$ for the enlarged direction tuple $(Z,U)$, so $N=m+2+r$. Regard $W$ as a closed subscheme in the enlarged direction projective space by adjoining the equations $U_i=0$ to its old equations. Extend $Q$ by ignoring $U$. Let $S$ be the original spatial scheme in the old subspace, now defined by
\[
 U_i=0,\quad XY=Q(Z),\quad F_\nu(Z)=0 .
\]
The $F_\nu$ have positive direction degree and generate the original ideal sheaf. Take $r>\dim S$ and increase it to ensure $N\ge5$. The dimension of $S$ has already been determined inside the old subspace, so there is no circular choice.

We require equations $G_e(Z')$ indexed by pairwise distinct degrees $e\ge3$, cutting out precisely $W$ in the enlarged direction space. Here is an explicit construction over any field. For every original generator $f$, including each new coordinate equation, and every direction coordinate $Z'_j$, choose a positive integer $k(f,j)$ so that the integers
\[
                        e=\deg f+k(f,j)
\]
are all distinct and at least three. Put $G_e=f(Z')(Z'_j)^{k(f,j)}$. Every new polynomial belongs to the old ideal. Conversely on the chart $Z'_j=1$ every generator $f$ is recovered up to a unit from its polynomial with that index $j$. Thus equality holds as ideal sheaves, including over nonreduced tests. This procedure increases the degrees, but the maximum $E$ is fixed before the hypersurface degree is chosen. Pad $E$ to at least three if the list is empty.

For $d>E+3$ start from the homogeneous polynomial
\begin{equation}\label{eq:master}
 H^0_d=(X^{d-2}+Y^{d-2})(XY-Q(Z'))
               +\sum_e X^{d-e}G_e(Z').
\end{equation}
Every term vanishes on $S$. Let $I_p,I_q,I_S$ denote the respective ideal sheaves in $\PP^N$. Vary the polynomial by any degree-$d$ section of
\[
                         J= I_S\cap I_p^{E+1}\cap I_q^3 .
\]
The restrictions of $H_d=H_d^0+\Delta$ to the indicated jets are now fixed, and $S$ is still a closed subscheme of the hypersurface. At $p$ the linear term in the chart $X=1$ is $Y$; at $q$ in the chart $Y=1$ it is $X$. Thus both points are smooth for all these choices. Moreover the restriction to the axis line is nonzero, since its derivative at $p$ in the direction of that line is one. This excludes a double cover of the line or a reducible conic containing the line. We shall show that these jet restrictions prevent all extra maps, even before choosing a smooth member.

\subsection{The equation of a conic on a test base}
Let a stable-map family to $H_d$ with the given marks be tested on an affine base, locally trivializing its direction line as in Proposition~\ref{p:span}. Its plane has coordinates $[X:Y:T]$ and $Z'=bT$. The image is a plane conic with a single quadratic equation. For completeness, use $H^0(C,\cL^2)$, of rank five with vanishing $H^1$ by the same normalization calculation as for $\cL$. The six quadratic monomials in three plane coordinates map onto it on fibres and hence relatively. The kernel is a line subbundle commuting with base change. Its local generator vanishes on the axes, so its $X^2$ and $Y^2$ coefficients are zero as elements of the test ring. Its $XY$ coefficient is nonzero at each geometric point: otherwise the equation is divisible by $T$ and its conic contains the axis line. This would contradict noncontainment of the line in $H_d$. Normalize the unit coefficient to one. Write the relation as
\begin{equation}\label{eq:ansatz}
                  XY+A XT+B YT+D T^2=0 .
\end{equation}
The family it defines is flat; division by the monic leading monomial $XY$ works as in Section~\ref{s:equations} (use a graded monomial order with $X>Y>T$). Fibrewise the image and this conic have equal Hilbert polynomial, so they agree relatively by the flat-kernel argument. This derivation of the normalized equation holds on a nonreduced base without taking square roots or inverting two.

In the chart $X=1$ a formal branch at the mark is obtained by the substitution
\[
       T=t,\quad Z'=bt,\quad
       Y=y(t)=-\frac{At+Dt^2}{1+Bt}
                =-At+(AB-D)t^2+\cdots .
\]
The denominator has constant term one over any ring. Each element of $I_p^j$ pulls back into $(t^j)$ since every coordinate vanishing at $p$ pulls back into $(t)$. The restriction of $H_d$ vanishes on this branch. Its terms through order two agree with $y(t)-Q(b)t^2$. Comparing the coefficient of $t$ gives $A=0$, and that of $t^2$ now gives $D=-Q(b)$. At $q$ use $Y=1$ and solve instead for $X=-(Bt+Dt^2)/(1+At)$. The linear coefficient of $H_d$ at $q$ is $X$, forcing $B=0$. These are equalities in the base ring. In particular the geometric nodal case $Q(b)=0$ causes no division by a zero smoothing parameter.

Substitute the resulting exact branch $X=1,\ T=t,\ Y=Q(b)t^2$ in \eqref{eq:master}. The first summand vanishes identically. The remaining terms give
\[
                  \sum_e G_e(b)t^e\equiv0\pmod{t^{E+1}},
\]
because $\Delta$ belongs to $I_p^{E+1}$. The exponents are distinct and at most $E$, hence every $G_e(b)$ vanishes in the test ring. By the chart generation argument $b$ belongs to $W$ scheme-theoretically. In particular all its extra coordinates are zero. Conversely such a direction gives the conic $XY=Q(b)T^2$ inside $S$ and therefore inside every member $H_d$. The two constructions are inverse by the recovered plane and normalized equation. This proves universality, including triviality of automorphisms, for the whole affine space of equations under consideration.

\subsection{Smoothness away from the marked jets}
It remains to exhibit a member that is smooth away from $p,q$. At a geometric point $z$ of $S$ different from $p,q$, at least one old direction coordinate $Z_j$ is nonzero. Indeed the two axes are the whole set of points of $S$ with $Z=0$. The $r$ independent variations
\[
                             U_i Z_j^{d-1}\quad(1\le i\le r)
\]
belong to $H^0(\PP^N,J(d))$: they vanish on the old subspace and to order at least $d$ at each mark. At $z$, their derivatives in the $r$ added normal directions form a nonzero scalar multiple of the identity. Failure of smoothness there imposes at least $r$ independent affine linear conditions on the perturbation. The union over $S\setminus\{p,q\}$ has incidence dimension at most the parameter dimension plus $\dim S-r$, strictly less than the parameter dimension. This calculation uses geometric points only to test smoothness of the hypersurface. The ideal $I_S$ that enforces the conic family has never been reduced.

On $\PP^N\setminus S$, $J$ is the unit ideal sheaf locally because both marks belong to $S$. For all large $d$ the sections of $J(d)$ span unrestricted first jets at each point of this open. One uniform proof is to generate $J(d_0)$ globally for some fixed $d_0$. At a point outside $S$ some generating section $g$ is nonzero there. Multiplying by the sections of $\OO(d-d_0)$ separates all first jets for $d-d_0\ge1$, since multiplication by the local trivialization $g$ is invertible modulo the square of the maximal ideal. At each point, vanishing of the equation and vanishing of all $N$ first derivatives impose $N+1$ independent conditions. Incidence over the $N$-dimensional open again has smaller dimension than the parameter space. The projections of both incidences have proper closures. The complement contains rational perturbations because $\QQ$ is infinite. No generic smoothness assertion is being made for a linear system at a nonreduced base locus without checking its gradients there.

The chosen hypersurface is smooth. A hypersurface of positive dimension in $\PP^N$ with $N\ge 3$ is geometrically connected, for example by the exact sequence for $\OO(-d)$; hence this smooth one is geometrically integral. By adjunction
\[
 K_{H_d}=\OO_{H_d}(d-N-1).
\]
Weak Lefschetz gives the fundamental group and Picard claims, and identifies $H_2$ with that of projective space. For a degree-two class the two-marked virtual dimension is
\[
            (N-1)-3+2-2(d-N-1)=3N-2d .
\]
Thus a fixed projective scheme occurs in every sufficiently large hypersurface degree in this construction, on varieties of the same dimension, with arbitrarily negative virtual dimension. This proves Theorem~\ref{t:hyp}.

\subsection{Worked direction equations for a thick point}
To see why distinct Taylor orders matter, take $W\subset\PP^1$ cut out by $z_1^2=0$ and work on $z_0=1$. Ignoring the auxiliary ambient variables for this calculation, two permissible new equations are $G_3=z_0 z_1^2$ and $G_4=z_1^4$. They have the same projective zero scheme as $z_1^2$. With $Q=z_0^2$ the equality tested along the branch at $p$ is
\[
                    b_1^2 t^3+b_1^4 t^4=0\pmod{t^5}.
\]
The coefficient of $t^3$ already recovers $b_1^2=0$ on this chart. Combining the two summands at a single order would only yield one sum equation, which need not generate the same ideal. The other direction chart has no solutions. The additional ambient coordinates in the smoothness proof receive their own distinct orders by the same rule; these exclude first-order motion into the added directions as well as new geometric conics.

\section{Several prescribed fibres on one hypersurface}\label{s:simul}
The single-equation construction also distinguishes finitely many pairs of simple rational marks on the same Picard-rank-one target. We give a simultaneous form that controls curves outside the designated spatial schemes.

\begin{theorem}\label{t:simul}
Fix finitely many projective schemes $W_i/\QQ$ with projective embeddings and quadratic sections as in Theorem~\ref{t:hyp}. Fix an integer $D\ge2$. There are smooth hypersurfaces in one ordinary projective space, of every sufficiently large degree, with disjoint pairs $(p_i,q_i)$ of rational points, having the following properties.
\begin{enumerate}
\item The full degree-two evaluation fibre for the $i$th pair is $W_i$, with its specified universal conic.
\item Every geometric rational curve of hyperplane degree at most $D$ lies in one of the designated spatial schemes $S_i$. In particular no chain of curves each of degree at most $D$ connects a mark of one pair to a mark of another pair.
\end{enumerate}
The geometric Picard and fundamental group assertions of Theorem~\ref{t:hyp} hold simultaneously.
\end{theorem}
\begin{proof}
Put the old spatial spaces in disjoint coordinate blocks of one projective space. Distinct blocks have empty projective intersection. Add a common set of $r$ unused coordinates with $r>\max_i\dim S_i$, and let $S$ denote the closed disjoint union of the spatial schemes. For each pair choose its own axis coordinates $X_i,Y_i$. All other coordinates, including all coordinates of other blocks, are direction coordinates relative to that pair. In the $i$th direction projective space the equations for the embedded $W_i$ include all coordinates outside its own block. Form $G_{i,e}$ as above and let $E$ be at least every exponent. These choices depend on the ambient dimension and the prescribed schemes, not on the final hypersurface degree.

There is a subtlety in imposing all the jets at once. A polynomial constructed solely for the $i$th pair might fail to vanish on the other spatial schemes. Instead prescribe the zero section of $\OO(d)$ on $S$ and prescribe the jet of \eqref{eq:master} on each of the fat point schemes $I_{p_i}^{E+1}$ and $I_{q_i}^3$ (here the notation means the scheme defined by that ideal). The jets agree with the zero section on their scheme-theoretic intersections with $S$, since near that pair $S$ agrees with $S_i$ and its master polynomial belongs to $I_{S_i}$. They therefore glue to a section on the union $T$ of $S$ and the fat points. Indeed for two closed ideals $I,J$ one has the exact sequence of rings
\[
 0\longrightarrow R/(I\cap J)
 \longrightarrow R/I\oplus R/J
 \longrightarrow R/(I+J)\longrightarrow0 ,
\]
with the last arrow the difference. Iterate using that all the fat points are disjoint. For $d$ sufficiently large $H^1(I_T(d))=0$ by Serre vanishing, and the glued section lifts to a rational homogeneous polynomial $H^0$. Vary it by the full vector space $H^0(I_T(d))$. The difference of any such lift and the $i$th master polynomial has the required vanishing order at both $i$th marks. Thus the Taylor recovery gives the necessary direction equations. The sufficient direction follows from vanishing on all of $S$. This proves (1) throughout the parameter affine space.

Smoothness at the marked points holds by their fixed linear jets. For $z\in S_i$ outside the axes choose an old $i$th direction coordinate $Z_j$ nonzero at $z$. Multiplying the added normal coordinates by $Z_j^{d-1}$ gives variations with independent derivatives there, vanishing on all blocks and to the required orders at every marked point. At marks in a different block $Z_j$ vanishes, so the high order there is automatic. The smoothness incidence dimension counts of Section~\ref{s:hypersurface} now give the usual nonempty open of smooth members.

We prove (2) by one more incidence estimate. Choose $d_0$ with $I_T(d_0)$ generated by global sections. For $e$ between $1$ and $D$, morphisms $\PP^1\to\PP^N$ of degree $e$ are parametrized by the open of tuples of $N+1$ binary forms of degree $e$ having no common root, modulo common scalar. Its dimension is at most
\[
                              m_e=(N+1)(e+1)-1.
\]
There is no need to divide by domain automorphisms for an upper bound. Take such a map $f$ whose image is not in $S$. A generating section $g\in H^0(I_T(d_0))$ is nonzero at some point of its image outside $S$. Choose ambient linear forms $L_0,L_1$ such that $f^*L_1/f^*L_0$ is nonconstant. This is possible since the map is nonconstant. For $k=d-d_0$ the pullbacks of the variations
\[
                      g L_0^{k-j} L_1^j,\qquad 0\le j\le k,
\]
are linearly independent. Dividing in the function field of the source by $f^*(gL_0^k)$ reduces a proposed relation to a polynomial relation over $\overline\QQ$ on a nonconstant rational function. Such a function is transcendental over the constant field. Therefore the condition that the varying hypersurface contain this image has codimension at least $k+1$, or is empty if the affine system is inconsistent.

The locus of maps with image outside $S$ here means those whose image is not contained in $S$; it is open, since vanishing of a finite list of pulled-back equations is closed on the coefficient charts. The incidence of such maps with hypersurfaces containing them is of finite type. Once $k+1>\max_{e\le D}m_e$, each incidence has dimension strictly smaller than the parameter space. Remove their finitely many image closures and choose a rational smooth member in the remaining nonempty open. Any integral geometric rational curve of degree at most $D$ has normalization $\PP^1$ and its normalization map, composed with inclusion, has that degree. Hence it lies in $S$. A reduced curve with support in the closed scheme $S$ factors through it, and an irreducible curve in the disjoint union lies in one component block. A connected chain of such curves cannot change blocks. This proves (2).
\end{proof}

For rational-chain applications the order of quantifiers is worth recording. The threshold $D$ is declared before $d$ is chosen. The proof does not exclude curves of unbounded degree on one fixed hypersurface. Conversely part (1) is a scheme-theoretic assertion with no loss of infinitesimal information at degree two. Part (2) concerns geometric curves of a range of degrees and does not identify their moduli schemes in those other degrees.

\begin{corollary}[A common ambient variety for local comparisons]\label{c:onehyp}
Any finite number of proper arithmetic witness schemes, including spectra of nonisomorphic number fields and smooth projective varieties with different Brauer obstructions, occur as distinct two-point conic fibres on one smooth projective hypersurface with geometric Picard number one. Distinct labels can be made inaccessible to one another by chains whose steps have any preassigned degree bound.
\end{corollary}
\begin{proof}
Choose projective embeddings of the witnesses and apply Theorem~\ref{t:simul}. The geometric Picard group follows from weak Lefschetz and the hyperplane generator as in the absolute proof. The statement about chains uses that the designated marks lie in disjoint spatial blocks.
\end{proof}

\subsection{Comparison with a one-point line problem}
In a hypersurface equation expanded near a point $p$ as a sum of homogeneous Taylor terms, a line through $p$ in direction $v$ is contained in the hypersurface precisely when each term vanishes at $v$. This is the classical description of the variety of lines through a point (see \cite{KSC}). It explains why prescribing the successive homogeneous coefficients can encode many direction equations in a single hypersurface. For two fixed points and degree one, no direction remains; Proposition~\ref{p:minimal} applies. For degree two the direction is recovered from a plane and one must also solve for the three remaining coefficients of its quadratic equation. Merely copying the line argument would allow extra embedded conics or a multiple line. The two low-order jet conditions, the ordinary line exclusion, and relative flatness account for those possibilities.

\section{Preserving bounded-degree stable-map stacks on a hypersurface}\label{s:bounded}
The coefficient construction in Section~\ref{s:hypersurface} is explicit and gives bounds on the degrees of its equations. A different argument removes the need to choose individual directions in advance. It replaces a projective target by a smooth hypersurface without changing any of its genus-zero stable maps up to a prescribed positive degree. Here the statement concerns all families of maps, including maps with contracted components and maps with automorphisms.

\begin{theorem}[Preservation of bounded-degree stable maps]\label{t:stacks}
Let $S\subset\PP^m_\QQ$ be a projective scheme, with its hyperplane polarization, and let $D\ge1$. After a linear inclusion $\PP^m\subset\PP^N$, for every sufficiently large $d$ there is a smooth degree-$d$ hypersurface $H\subset\PP^N$ containing $S$ as a closed subscheme such that
\[
                   \M_{0,n}(S,e)\ \xrightarrow{\ \sim\ }\
                   \M_{0,n}(H,e)
       \quad(1\le e\le D,\ n\ge0).
\]
The map is induced by inclusion. Composing either evaluation with the inclusion in $\PP^N$ gives the same morphism. The assertion holds after arbitrary base change from $\QQ$. The integer $N$ may be chosen before $D$ and $d$. It may be chosen so that $H$ has geometric Picard group $\ZZ$, trivial geometric fundamental group and ample canonical bundle.
\end{theorem}

In particular an immersed curve with a double cover in the range of degrees retains its automorphisms. The assertion is stronger than saying every geometric rational curve of degree at most $D$ lies in $S$. To prove it we have to recover the ideal of a substack from coefficients of one equation. Geometric point counts, dimensions of tangent spaces at rational points, and integral closure of ideals are all insufficient for this purpose.

\subsection{Testing the generators of an ideal at every point}
We use a finite type parameter scheme $M$ over a field. It may be nonreduced. Suppose $I$ is a coherent ideal sheaf on $M$. A finite list of sections $s_i$ of locally free sheaves defines an ideal by taking all their coefficients in local frames. This is intrinsic: the coefficient ideal of a section of $E$ is the image of $E^\vee\to\OO_M$ under pairing with that section. If the coefficients lie in $I$, the section factors uniquely through $I\otimes E\subset E$. For $x$ a geometric point this produces a vector in $(I\otimes k(x))\otimes E_x$. This vector can be nonzero even when the value of the section in $E_x$ itself is zero.

\begin{lemma}[Detecting equality of coefficient ideals]\label{l:nakayama}
Let $I$ be generated by the coefficients of a finite list of sections. Let $s$ be another section of a vector bundle with coefficient ideal $J\subset I$. Then $I=J$ if and only if for every geometric point $x$ and every one-dimensional quotient $\lambda:I\otimes k(x)\twoheadrightarrow L$ the image of $s$ in $L\otimes E_x$ is nonzero.
\end{lemma}
\begin{proof}
If $J=I$ its coefficients span $I\otimes k(x)$, so no nonzero functional can annihilate all of them. Conversely if their span is a proper subspace, there is a one-dimensional quotient killing it. Absence of such quotients gives surjectivity onto $I\otimes k(x)$ at every geometric point. Equivalently $(I/J)\otimes k(x)=0$ at every such point. This implies $I/J=0$ by Nakayama and faithful extension of residue fields. The projectivization $P=\Proj_M(\operatorname{Sym} I)$ in the quotient convention parametrizes exactly these quotients. It is projective of finite type over $M$ even if $I$ is not locally free. Points where $I\otimes k(x)=0$ contribute no test, as required.
\end{proof}

For example take $I=(u^2,uv,v^2)$ in $k[u,v]$ at the origin. Its fibre $I/(u,v)I$ has dimension three, even though all its elements evaluate to zero as ordinary polynomial values at the origin. The elements $u^2,v^2$ do not generate $I$. They have the same common zero set as $I$ and even the same integral closure, but a linear functional on the three-dimensional fibre selecting $uv$ distinguishes the two ideals. This is why the projectivization in the lemma uses the module of actual ideal generators. Conditions merely on limiting directions of geometric arcs would risk discarding precisely this information.

\subsection{Sections along a stable map}
Fix $e>0$ and first take $n=0$. The genus-zero stable-map stack $\M_{0,0}(\PP^N,e)$ is of finite type and has a universal curve in the stack sense. Take a surjective smooth scheme atlas $M\to\M_{0,0}(\PP^N,e)$ of finite type; a finite union of charts suffices by quasi-compactness. Write $\pi:C\to M$ for the pulled-back universal nodal curve and $f:C\to\PP^N$ for its map. Put $\cL=f^*\OO(1)$. For each $a\ge0$ the sheaf
\[
                         E_a=\pi_*(\cL^{\,a})
\]
is locally free of rank $ae+1$ and commutes with arbitrary base change. On a geometric fibre the multidegrees of $\cL$ on the rational components are nonnegative. Remove a leaf and use the normalization sequence. On the leaf a nonnegative line bundle has surjective evaluation at its one joining node and vanishing $H^1$. Induction yields vanishing on the entire tree, and Euler characteristic gives the rank. Flatness and cohomology and base change give the family statement.

Choose $\ell$ such that the sheaf $I_S(\ell)$ on $\PP^N$ is generated by finitely many homogeneous polynomials $G_1,\ldots,G_h$ of degree $\ell$. On $M$ these yield sections $s_i$ of $E_\ell$. The ideal $I$ of all their coefficients cuts out exactly the subfunctor of maps factoring through $S$. Indeed on any base change the restriction of a polynomial is a global section of the pulled-back $\cL^\ell$. It vanishes as a section on the entire curve exactly when its pushforward section is zero. The generators cut out $S$ as an ideal sheaf, hence all restrictions vanish if and only if the map factors through $S$. This criterion holds over arbitrary test rings; on an affine chart of $M$ it is just the zero scheme of the list of vector-bundle sections. It is also compatible with changing the atlas.

For $k\ge0$ consider the rational vector space
\[
                         V_k=H^0(\PP^N,I_S(\ell+k)).
\]
Every member $H$ has restriction $s_H$ in $I\otimes E_{\ell+k}$: it vanishes on the universal family over $V(I)$ by the factorization just proved. This conclusion holds even when $H$ is not supplied as an explicit sum of multiples of the chosen generators. For our dimension bound it is enough that $V_k$ contains all products $G_i L$ with $L$ a form of degree $k$.

\begin{lemma}[Rank on a coefficient quotient]\label{l:amplification}
Over any geometric point $(x,\lambda)$ of $P=\Proj_M(\operatorname{Sym} I)$, the linear map
\[
 V_k\otimes k(x)\longrightarrow L\otimes (E_{\ell+k})_x,\qquad
                  H\longmapsto\lambda(s_H)
\]
has rank at least $k+1$.
\end{lemma}
\begin{proof}
Trivialize the quotient line $L$ and choose $i$ for which the image $u=\lambda(s_i)\in H^0(C_x,\cL_x^\ell)$ is nonzero. Such an $i$ exists since their coefficients generate $I$. There is a component $C_0$ on which $f_x$ is nonconstant and $u$ is not identically zero. To prove this, suppose $u$ were zero on every nonconstant component. It restricts to a constant section of a trivial line bundle on each contracted component. Equality of the two values at each joining node propagates zero from a nonconstant component through its adjacent contracted tree. The domain is connected and has a nonconstant component since $e>0$. Thus $u$ would vanish on every component and hence on the reduced curve, a contradiction.

Choose two linear forms $L_0,L_1$ whose ratio after pullback to $C_0$ is nonconstant and whose denominator is not identically zero there. These exist because $f_x(C_0)$ has positive dimension. The images of
\[
                       G_i L_0^{k-j}L_1^j,\qquad 0\le j\le k,
\]
on the coefficient quotient are precisely $u\,f_x^*(L_0^{k-j}L_1^j)$. This identity follows by multiplying sections before pushforward. In local frames the multiplication is a matrix of regular functions on the base; applying $\lambda$ to the coefficients reduces those matrix entries to their values at $x$. Were these $k+1$ images dependent, on $C_0$ division by the nonzero rational section $u\, f_x^*L_0^k$ would give a nonzero polynomial of degree at most $k$ annihilating the nonconstant rational function $f_x^*(L_1/L_0)$. This is impossible over an algebraically closed field. Thus their images are independent. Linear forms with geometric coefficients may be used at a geometric test point, since the rational space of all forms spans its base extension.
\end{proof}

\subsection{A single hypersurface imposing all the coefficients}
On the projective scheme $P$ over $M$ the universal quotient line and the pullback of $E_{\ell+k}$ give a bundle-valued linear map from the constant parameter space $V_k$. Let $\mathcal B_k\subset P\times V_k$ be its zero incidence; it is closed because the map is algebraic. By Lemma~\ref{l:amplification} the fibre over each geometric point of $P$ has dimension at most $\dim V_k-k-1$. Therefore
\[
                 \dim\mathcal B_k
                    \le\dim P+\dim V_k-k-1 .
\]
The scheme $P$ and its dimension have been fixed at degree $\ell$, independent of $k$. If $P$ is empty there are no bad conditions. Otherwise take $k\ge\dim P$. The closure of the projection of $\mathcal B_k$ to $V_k$ is proper. For a rational $H$ outside it, Lemma~\ref{l:nakayama} identifies the ideal of coefficients of $s_H$ with $I$ on $M$. Both are the pullbacks of closed substacks defined by factorization of the universal map. Equality can be checked after the faithfully flat smooth surjective atlas, including for ideal sheaves on the stack. This proves equality of the unmarked positive-degree stable-map stacks inside the common ambient stack.

Perform this argument for the finitely many integers $1\le e\le D$, using a common $\ell$ and the maximum of the finitely many resulting dimensions of $P$. The rational vector space of hypersurface equations is the same for all these tests. A finite intersection of the nonempty open subsets of this affine space remains nonempty. Thus the inclusion has the required effect in all unmarked degrees in the stated range at once.

For $n>0$, forgetting the marks of a family of degree $e>0$ and stabilizing gives the usual unmarked stable map and a contraction of domain curves over the base. The original morphism to projective space factors through that contraction and the stabilized morphism, by the defining property of stabilization of stable maps \cite{FP,AV}. Hence if the stabilized map factors through $S$, so does the original marked map over the same base. Conversely maps to $S$ compose with $S\hookrightarrow H$ and remain stable because contraction of a component is unchanged by a closed immersion. The factorization, when it exists, is unique; it neither adds nor deletes any isomorphisms between the resulting marked objects. This proves the claimed stack identification for every $n$ from the unmarked result. In particular the hypersurface degree need not increase with $n$.

\subsection{Smoothness of the same hypersurface}
Use $r>\dim S$ fresh normal coordinates in the initial linear embedding, and pad to $N\ge5$. If $S$ is empty simply use enough coordinates and omit the along-$S$ test. At a geometric point of $S$ the sections $U_i L^{d-1}$ for a linear form $L$ nonzero there independently vary all $r$ normal derivatives. Thus the singularity incidence over $S$ has dimension smaller than the parameter dimension. Off $S$ first jets are freely variable in $I_S(d)$ for $d\ge\ell+1$, since a nonvanishing generator at a point can be multiplied by separating sections. The smoothness condition therefore contains a nonempty open in the same space of equations. Intersecting it with the open from the coefficient argument completes the proof. Using a projective space of dimension $N\ge5$ and increasing $d$ gives all remaining assertions by Lefschetz and adjunction. All constructions are over $\QQ$, and all comparisons of coefficient ideals were algebraic, hence survive base change.

For $e=0$ the assertion would generally be false: with three marks the stack of constant maps is the target itself. The use of $e>0$ in Lemma~\ref{l:amplification} is exactly where a section nonzero on a moving curve becomes available. If a degree bound is removed altogether, $k$ is no longer chosen larger than finitely many fixed parameter dimensions. The theorem proves positive-degree preservation for each range specified in advance. It does not identify virtual classes: obstruction theories depend on the ambient tangent complex even when the ordinary moduli stack is unchanged.

\section{Moving pairs on a single smooth hypersurface}\label{s:movehyp}
We apply Theorem~\ref{t:stacks} to the conic construction before smoothing its spatial slice. This gives the ordinary-hypersurface version of the relative theorem, including the arithmetic results where the marks vary.

\begin{theorem}[Relative hypersurface realization]\label{t:moving}
Let $W\subset B\times\PP^m$ be as in Theorem~\ref{t:relative}. There is one smooth hypersurface $H$ in ordinary projective space over $\QQ$ and two morphisms $p,q:B\to H$ with disjoint images for which the evaluation square of Theorem~\ref{t:relative} is cartesian in ordinary hyperplane degree two. The singular-domain subscheme is determined by the prescribed $Q$. The hypersurface may have arbitrarily large degree in a fixed ambient dimension. The same holds over a locally closed parameter scheme after embedding and taking its projective closure.
\end{theorem}
\begin{proof}
Embed the spatial slice $S\subset B\times\PP(V)$ of \eqref{eq:slice} into an ordinary projective space by the Segre--Veronese line bundle of weight three on each factor of $B$ and weight one on the spatial factor. On a degree-two stable map to $S$ the projections to the base factors are constant on geometric fibres by their weights. Lemma~\ref{l:constant} then identifies each projection with that of its mark over every test base. Thus Section~\ref{s:equations} identifies the entire selected evaluation scheme of $S$ with $W$. Now linearly include this ordinary ambient into a bigger projective space as in Theorem~\ref{t:stacks} and choose a smooth hypersurface containing the closed scheme $S$. The stable-map stacks for $S$ and $H$ agree in degree two. To compare evaluation fibres observe that equality of marked images in $H$ for maps factoring through $S$ is equality in $S$, since $S\to H$ is a monomorphism. Pull back the evaluation morphism along $(p,q)$. This recovers $W$ with its universal embedded conic. The labels simply give morphisms to $H$; the proof requires no global morphism back from $H$ to $B$.
\end{proof}

In particular let $W\to B$ be a projective morphism with $B$ projective over $\QQ$. Embed $B$ in $\PP^b$. Since $W$ is projective over $\QQ$, also choose an embedding of $W$ in $\PP^m$. The joint map embeds $W$ as a closed subscheme of $\PP^b\times\PP^m$: its graph is closed because the base is separated. Apply the theorem with parameter space $\PP^b$ and pull the evaluation square back to $B$. Since the original map factors through $B\hookrightarrow\PP^b$, the pullback recovers $W$ scheme-theoretically. This gives the assertion about projective families in the abstract.

In this passage the height of a map, computed in the chosen Segre--Veronese coordinates, is unchanged by the final linear embedding if we use coordinate subspaces: the operation appends zero coefficients. In particular Theorems~\ref{t:height}, \ref{t:ce} and \ref{t:localfields} and Proposition~\ref{p:twists} admit the same fixed smooth hypersurface for any prescribed finite list of their families, by using disjoint parameter labels first. Statements that require an ambient projection to the label space still use the product construction. The ordinary hypersurface version only needs the two given labelled morphisms. This distinction matters even for Picard groups: a high-dimensional smooth hypersurface of Picard rank one will not in general admit the product projections used to define the intermediate spatial model.

\begin{corollary}[A finite list of Hilbert polynomials for embedded curves]\label{c:pure}
Let $S\subset\PP^m$ be projective. After linear enlargement there are smooth hypersurfaces through $S$ inducing isomorphisms on the open Hilbert functors of geometrically pure locally Cohen--Macaulay curves for any prescribed finite list of Hilbert polynomials. The comparison is of ordinary functors with their scheme structures.
\end{corollary}
\begin{proof}
For each polynomial use the open of the projective Hilbert scheme of the enlarged projective space parametrizing curves with the stated fibre property. It is of finite type; it suffices equally to take the proof on any finite-type family of flat embedded curves with these fibres. Replace $E_a$ by $\pi_*\OO_C(a)$ on its universal flat curve. For all sufficiently large $a$ the higher cohomology vanishes uniformly and this bundle commutes with base change, by relative Serre vanishing, flatness and cohomology and base change. Take $\ell$ so large that this holds for all $a\ge\ell$ and that $I_S(\ell)$ is globally generated. Then the coefficient and incidence proof applies with the following replacement for Lemma~\ref{l:amplification}.

A nonzero section $u$ of $\OO_C(\ell)$ on a pure locally Cohen--Macaulay geometric curve has one-dimensional support. Indeed a section supported only at finitely many closed points would give a finite-length submodule of a locally free rank-one module over a one-dimensional local Cohen--Macaulay ring. A nonzerodivisor in its maximal ideal acts injectively on that module while a power would kill the submodule. Choose an irreducible component of the support, and two linear forms with nonconstant ratio on its reduction and with denominator a unit at its generic point in the local trivialization. A nonzero polynomial in the ratio is nonzero in the residue function field and is therefore a unit in the possibly nonreduced local ring at the generic point. It cannot annihilate $u$ there. The $k+1$ multiples are independent just as before. This proves equality of the coefficient ideals and of the two closed containment functors on this Hilbert open. Intersect the finitely many opens of hypersurface parameters with the smoothness open as in the theorem.
\end{proof}

This argument covers plane double lines in the pure Hilbert family. A nonzero section along such a line can be nilpotent and have zero value on the underlying reduced curve, but its germ at the generic point still cannot be annihilated by a scalar with nonzero residue there. In contrast, an embedded isolated point of a one-dimensional scheme could support a section detected by only its value and finitely many derivatives at that point. The purity assumption in the Hilbert assertion has a concrete role; the genus-zero stable-map assertion uses reduced nodal domains and degree positivity in its place.

\section{Bounds for a sparse hypersurface construction}\label{s:effective}
We give an effective version of the single-equation proof. It makes precise the cost of representing the hypersurface, as opposed to the cost of testing smoothness from an arbitrary input equation. Working with lists of monomials or with straight-line expressions for them avoids writing all $\binom{N+d}{N}$ possible coefficients of a homogeneous polynomial.

Take $h$ homogeneous generators $F_\nu$ of the direction ideal sheaf in $\PP^m$. Allow a redundant list. Let $a$ be at least two and at least their degrees. Take
\[
 r=m+4,\qquad N=m+2+r=2m+6 .
\]
This choice satisfies $r>\dim S$ since $S$ lies in $\PP^{m+2}$. The enlarged direction space has $M=m+r+1=N-1$ coordinates. After adjoining $r$ linear equations there are $h+r$ generators. Assign to the pairs $(f,j)$ of Section~\ref{s:hypersurface} consecutive integers from $a+1$ through $a+(h+r)M$. If the largest of these integers is $E$, we can take
\begin{equation}\label{eq:effective}
          E=a+(h+r)M,\qquad d=E+a+5 .
\end{equation}
In particular $d>E+3$ and $d>N+1$. Larger $d$ may be used.

\begin{proposition}[Explicit perturbations]\label{p:sparse}
For these choices there is an explicitly listed finite set of homogeneous perturbations generating a rational linear system in which the smooth members form a nonempty open. Every member of the affine translate \eqref{eq:master} has exactly the prescribed two-point conic evaluation functor. The list has polynomial size in $N,h$ and the sparse description of the original equations, counting exponent bit lengths.
\end{proposition}
\begin{proof}
Write $L_i$ for the homogeneous coordinate linear forms on the enlarged ambient space. Include $U_iZ_j^{d-1}$ for each added coordinate $U_i$ and old direction coordinate $Z_j$. These ensure smoothness can be imposed along $S$ away from the axes. Put $\mathcal G=\{XY-Q,F_1,\ldots,F_h,U_1,\ldots,U_r\}$, a list cutting out $S$. For every $g\in\mathcal G$ of degree $d_g$ include all products
\[
                    g L_i^{E+1} L_j^3 L_k^{d-d_g-E-5} L_l ,
\]
where $L_i$ vanishes at $p$, $L_j$ vanishes at $q$, and $L_k,L_l$ are any coordinate forms. The exponent is nonnegative by \eqref{eq:effective}. Every product has degree $d$ and belongs to $I_S\cap I_p^{E+1}\cap I_q^3$. Repeated occurrences or zero polynomials need not be removed when parametrizing their linear span.

At a geometric point $z$ outside $S$ some $g$ is nonzero. Since $z\ne p,q$ we can separately find $L_i,L_j$ nonzero at $z$ but zero at the prescribed mark. Choose $L_k$ nonzero at $z$. The resulting common multiplier of degree $d-1$ is nonzero there. Varying $l$, the last linear form spans the space of value and all first derivatives in any affine chart at $z$, as it is a hyperplane coordinate system in projective space. Multiplication by a nonzero local section is invertible on first jets. The two incidence estimates of the hypersurface proof apply verbatim to this smaller parameter space. This proves nonemptiness of its smooth open; the Taylor recovery used only membership of the variations in the indicated ideal, so it applies to every member. There are at most $(h+r+1)(N+1)^4$ products in the second list. Multiplication of an input polynomial by a monomial merely shifts its exponents; it does not expand powers of long polynomials. The $G_e$ in the master equation are of the same kind. The number of terms and the bit lengths of exponents have the stated polynomial bound.
\end{proof}

If coefficients of the inputs are rational, clear their denominators first. For the simple coordinate axes above the entire listed linear system then has integer coefficients provided $Q$ does. This allows a finite sampling statement. The classical discriminant of a degree-$d$ homogeneous form on $\PP^N$ over characteristic zero is homogeneous of degree $(N+1)(d-1)^N$ in the coefficients. For our purpose the resultant formula alone suffices: the partial derivatives have degree $d-1$ and the multivariate resultant has degree $(d-1)^N$ in the coefficients of each partial derivative. Euler's identity makes its nonvanishing equivalent to smoothness of a positive-degree hypersurface in characteristic zero. These standard properties of the resultant are given in \cite{GKZ}.

\begin{corollary}[Sampling a smooth target]\label{c:sampling}
Let $\Delta=(N+1)(d-1)^N$ and choose each perturbation coefficient independently and uniformly from $\{0,\ldots,2^b-1\}$. For $b\ge\lceil\log_2\Delta\rceil+j$ the probability of a singular hypersurface is at most $2^{-j}$. The evaluation-fibre identity has no exceptional coefficient choices.
\end{corollary}
\begin{proof}
The partial-derivative resultant on the affine parameter space is a polynomial of degree at most $\Delta$. It is nonzero by Proposition~\ref{p:sparse}. For a nonzero polynomial of total degree $d'$ over a field, the proportion of zeros on a finite product grid $S^n$ is at most $d'/|S|$. This follows by induction on $n$: view the polynomial as a polynomial of degree $k$ in the last coordinate, bound the rows with vanishing leading coefficient using degree at most $d'-k$, and on every other row use at most $k$ roots. Apply this bound to the resultant. Exact recovery of the conic equations was independent of the resultant.
\end{proof}

The integer $\Delta$ can be much larger than the number of variables. Its bit length is only $O(\log(N+1)+N\log d)$. An algorithm can therefore produce random coefficients of sufficient bit length without computing the resultant. Deterministic production of some smooth member follows by search with a smoothness test, with no polynomial running time claimed for that search. A further deterministic version uses an independent indeterminate for each coefficient and works over the purely transcendental extension of $\QQ$: the generic member is smooth since the nonzero resultant is invertible in the function field.

\section{A finite enumerative application}\label{s:count}
Take a Boolean formula in conjunctive normal form with clauses of at most three literals. The number of its satisfying assignments can be represented exactly by the number of conics through two rational points. We describe the witness scheme so that the count has no geometric multiplicities or hidden solutions at infinity. The target and the ambient dimension vary with the formula. This application has no computational hypothesis about algebraic circuits.

\begin{theorem}\label{t:sat}
From a 3-CNF formula $\Phi$ in $n$ variables one can produce a polynomial-size sparse family of hypersurfaces over $\QQ$ in $\PP^{2n+6}$, with two fixed rational marks, such that the degree-two evaluation scheme of every member is the disjoint union of one copy of $\Spec\QQ$ per satisfying assignment. All these conics are smooth. The generic member is smooth with ample canonical bundle. An integer member chosen as in Corollary~\ref{c:sampling} is smooth with probability at least $1-2^{-j}$, with coefficient bit lengths polynomial in the input length and $j$.
\end{theorem}
\begin{proof}
Use direction coordinates $[z:x_1:\cdots:x_n]$ and impose $x_i^2-zx_i=0$. On $z=0$ they force every $x_i$ to vanish at every geometric point. There is consequently no projective fibre at infinity, even as a nonempty scheme supported there. In the chart $z=1$, the algebra of the Boolean cube is the product of $2^n$ copies of $\QQ$, by the Chinese remainder theorem applied successively to $x_i(x_i-1)$. The corresponding characters take exactly the two values zero and one independently.

For a positive literal in variable $i$ use the factor $z-x_i$, and for a negative literal use $x_i$. Their product over a clause is one at the unique pattern making every literal false (when that pattern exists) and zero at all satisfied patterns, in the chart $z=1$. Impose vanishing of this product for each clause. A sum of the resulting ideals in the product of fields removes precisely those factors where some clause fails. The quotient is still a product of fields, with one copy of $\QQ$ per satisfying assignment. Repeated literals and tautological clauses obey the same rule. A formula with an empty clause can be handled at once by the unit direction ideal sheaf, using all the coordinate forms as equations for the empty projective scheme. For zero variables the same projective convention reduces the formula to the empty or one-point scheme.

Take $Q=z^2$. The projective direction schemes are supported inside $z=1$ in affine coordinates, and on that chart all conics $XY=T^2$ are smooth. Lemma~\ref{l:positive} and the jet conditions give precisely one unparameterized marked conic per surviving direction and exclude all other maps. Use $m=n$, $a=3$ except for a harmless larger value to accommodate any padded input, and apply Proposition~\ref{p:sparse}. Each clause has at most eight monomials after expansion, each with bounded coefficient, and the exponent choices and ambient dimension are polynomial in the length of the input. A random member is a sum of polynomially many monomial shifts of these equations. Even on collecting terms the coefficient bit lengths rise by at most the logarithm of the number of summands in addition to the chosen random bit length. The sampling conclusion follows.
\end{proof}

The passage from assignments to conics is parsimonious: no auxiliary witness multiplicity has to be divided out. It counts points of the geometric fibre, rational points, and its length by the same integer on this family. If an algorithm is specified only for smooth hypersurfaces, the random specialization is a promise-preserving reduction with the stated probability, rather than a deterministic polynomial-time reduction to that promise domain. Over the generic coefficient field the construction is deterministic. For compact notation the generic parameter family is supplied by the explicit sparse expressions; expanding a polynomial in \emph{all} monomials up to degree $d$ would give a different input model. These qualifications separate the counting consequence from the field-level Diophantine undecidability of Theorem~\ref{t:ce}.

\begin{example}
Take $\Phi=(x_1\lor x_2)\land(\neg x_1\lor x_2)$. Its direction scheme is cut out by the two Boolean quadrics and the two equations $(z-x_1)(z-x_2)=x_1(z-x_2)=0$. On $z=1$ their sum gives $1-x_2=0$, and the only remaining equation is $x_1^2=x_1$. There are exactly two conics. In a local Artinian test ring both idempotents lifting a fixed residue value are unique, so neither conic has a first-order deformation through the fixed marks. By comparison the length-two scheme of Section~\ref{s:jets} gives one conic with infinitesimal deformations. Both evaluation schemes have length two. Their geometric counts differ, and the construction records this difference.
\end{example}

\section{A smooth target with the prescribed slice}\label{s:smooth}
Write $U=B\times\PP(V)$ and $u=\dim U$. Introduce one auxiliary projective factor $\PP^r$ with a rational point $o$, and set
\[
  A=U\times\PP^r,\qquad F=U\times\{o\},\qquad d_A=u+r.
\]
The extra directions serve two purposes. Their derivatives make the ambient complete intersection smooth even along a nonreduced slice. Their contribution to the polarization prevents a degree-two curve through the marks from moving into them. A bound on degree alone proves the latter claim on geometric fibres. For the functor of families a descent argument is also needed.

\subsection{Extending the defining sections}
Embed $S$ in $U$ by \eqref{eq:slice}. Take a sufficiently positive multidegree $\mathbf a$ on $U$ so that $\OO_U(\mathbf a)I_S$ is globally generated. Choose $c\ge1$ generators $s_1,\ldots,s_c$; zero sections may be appended. We may and do take every entry of $\mathbf a$ positive and the entry $a_{\rm sp}$ on the spatial factor strictly greater than $\dim\PP(V)+1$. Let $r$ be large enough that
\begin{equation}\label{eq:room}
 r-c+1>\dim S,\qquad d_A-c\ge4 .
\end{equation}
For an integer $b\ge3$ put $L=\OO_U(\mathbf a)\boxtimes\OO_{\PP^r}(b)$. Extend each $s_i$ to a section of $L$ whose restriction to $F$ is $s_i$ in a common trivialization at $o$. The affine space of all such extensions is nonempty. We prove existence of extensions defining a smooth complete intersection $Y$ of dimension $d_A-c$, together with the complete sequence of smooth intermediate intersections used below.

First, at a geometric point of $S$ the normal derivatives of the $c$ sections give an arbitrary $c$ by $r$ matrix as the extensions vary. Indeed products of sections of $\OO_U(\mathbf a)$ nonzero at the point with sections vanishing at $o$ and having prescribed first derivatives there give independent variations. A $c$ by $r$ matrix of rank $<c$ has codimension $r-c+1$ for $r\ge c$. This follows by specifying a hyperplane containing its image, at cost $r$ conditions and with at most $c-1$ parameters for the hyperplane. By \eqref{eq:room}, the incidence of a bad matrix and a point of $S$ has dimension less than that of the parameter space. Its image lies in a proper closed subset after taking closure. Outside that subset the differentials are independent along all geometric points of $S$. The dimension count uses the underlying topological space of $S$, while the exact restriction of sections retains the prescribed scheme structure.

For a clean proof about intermediate intersections increase $r$, if necessary, to satisfy
\[
                         r-c+1>u .
\]
Then the same matrix argument for the first $i$ rows works even at all points of $F$ for $1\le i\le c$. For each $i$ the relevant codimension is $r-i+1$. Imposing this stronger property makes the Lefschetz argument independent of possible singularities of partial zero sets on the slice.

At a point of $A\setminus F$ variations of the sections fixing their restriction to $F$ span the full spaces of first jets. In fact choose a linear form on $\PP^r$ vanishing at $o$ and nonvanishing at the projected point. Its square times sections of $\OO_U(\mathbf a)\boxtimes\OO(b-2)$ supplies all first jets there, because the latter bundle is very ample. Multiplication by a nonvanishing local function is an automorphism on first jets. For the first $i$ equations to vanish and have dependent differentials imposes codimension
\[
                  i+(d_A-i+1)=d_A+1
\]
in the space of jets. Allowing the point to vary contributes dimension $d_A$. Removing the closures of these finitely many incidences leaves a nonempty open of the affine parameter space. Its rational points are dense over $\QQ$. Select one. The zero schemes $Y_i$ of the successive prefixes are smooth, of the expected codimension wherever nonempty. They contain $S$, which contains the axes even when $W$ is empty. The ambient $A$ is geometrically connected, and each next section cuts an ample effective Cartier divisor in the preceding smooth connected scheme. The connectedness assertion used inductively follows either from weak Lefschetz or the exact sequence of the divisor and Kodaira vanishing. The dimensions in \eqref{eq:room} suffice at every step. Hence $Y=Y_c$ is smooth, geometrically connected and geometrically integral. By restriction of ideals we have the exact scheme-theoretic equality
\[
                        Y\times_{\PP^r}\{o\}=S .
\]
No resolution of $S$ has been used. A resolution would generally change its nonreduced evaluation fibres.

\subsection{Adjunction and fundamental group}
Write $u_i$ for the dimensions of the individual factors of $U$, including the spatial one, and $a_i$ for the entries of $\mathbf a$. Adjunction gives
\[
 K_Y = \OO_A\big((ca_i-u_i-1)_i,\ cb-r-1\big)\big|_Y.
\]
We may take all $a_i>u_i+1$ at the start and take $b$ large after $r$ has been chosen. All displayed coefficients are then positive. The restriction is ample. The topological Lefschetz hyperplane theorem for a smooth ample divisor gives an isomorphism on $\pi_1$ at each step in the flag $A\supset Y_1\supset\cdots\supset Y$. A product of complex projective spaces is simply connected. Therefore $Y(\CC)$ is simply connected, and comparison of finite covers gives the trivial geometric étale fundamental group. The same reasoning applies to any prescribed finite list of low cohomological degrees by increasing the final dimension. References for the Lefschetz theorems are given in \cite{Lefschetz,SGA}.

\subsection{Freezing every base direction over test schemes}
Use on $A$ the very ample line bundle of weight one on $\PP(V)$ and weight three on every other nontrivial factor. Its complete product embedding, restricted to $Y$, is the fixed embedding used for degrees and heights. On any geometric rational component a map to a projective factor has nonnegative integral degree. Total degree two therefore forces degree zero in every weight-three factor. Hence the projection onto that factor is constant on each component and, by agreement at nodes, on the connected geometric fibre.

\begin{lemma}[A constant projection in a family]\label{l:constant}
Let $\pi:C\to T$ be a family of connected nodal curves of arithmetic genus zero with a section $s$. If $g:C\to P$ for a projective space $P$ is constant on every geometric fibre, then $g=(g s)\pi$ as morphisms.
\end{lemma}
\begin{proof}
Cover $T$ by opens on which $gs$ lands in an affine coordinate chart $D$ of $P$. Over such an open, the image of no geometric point of $C$ lies outside $D$, by the hypothesis. The morphism thus factors through $D$, an open subscheme, even when $C$ has nilpotents. For a genus-zero tree, $H^0(\OO)=k$ and $H^1(\OO)=0$. These facts follow by successively removing a leaf and using the normalization sequence at its joining node. Cohomology and base change give $\pi_*\OO_C=\OO_T$ universally, with the unit map the isomorphism. Functions defining the map to the affine chart are therefore pulled back uniquely from $T$. Composing with the section identifies these functions with the coordinate functions of $gs$. Gluing the chart equalities proves the claim.
\end{proof}

Given the marked evaluations at $(p(a),q(a))$, the section at the first mark fixes both the auxiliary projection at $o$ and the projection to $B$ at $a$ scheme-theoretically. A family to $Y$ therefore factors through the exact slice $S$ over the given map $a:T\to B$. Conversely a family in that slice gives a family to $Y$ with the same degree. The proof of Theorem~\ref{t:relative} now follows from the inverse constructions of Section~\ref{s:equations}. With $B=\Spec\QQ$ this proves the isomorphism in Theorem~\ref{t:main}. For readers using coarse spaces, the locus of embedded maps is open about the entire marked fibre. Its objects have trivial stabilizers and it is an algebraic space equal to its coarse space there. One may also use the base-change theorem for tame coarse spaces on a pullback along target evaluation, locally by taking invariants in characteristic zero. The stack statement already gives a fine representing scheme and avoids any rational field-of-moduli issue.

\section{The curve class, the virtual dimension, and the degree threshold}\label{s:class}
The curve class can be fixed before taking the evaluation fibre. Over $\CC$, the integral homology form of weak Lefschetz identifies $H_2(Y,\ZZ)$ with $H_2(A,\ZZ)$ when $\dim Y\ge4$. The latter is free on the line classes in the projective factors. All the conics have intersection zero with the base and auxiliary hyperplanes and intersection two with the spatial hyperplane. Their common class is twice the spatial line class in this identification. There is no assertion that these coordinates alone make a line through the two marks exist.

\begin{proposition}[Negative virtual dimension]\label{p:negative}
Given $J$ and a nonnegative integer $n_0$, the construction can arrange
\[
 \vdim \M_{0,n}(Y,\beta)<-J\quad(0\le n\le n_0)
\]
for the common conic class $\beta$. The ordinary two-point fibre is still $W$. In particular the virtual fundamental class in these degrees vanishes when $J\ge0$.
\end{proposition}
\begin{proof}
In dimension $N=u+r-c$, genus zero and class $\beta$, the virtual dimension is $N-3+n-K_Y\cdot\beta$. Adjunction computes the last term exactly:
\[
                 K_Y\cdot\beta=2(ca_{\rm sp}-\dim\PP(V)-1).
\]
It is important that the number of auxiliary directions added to make $Y$ smooth also increases $N$. To see that the desired estimate survives this cost, take $r=c+u+2$. Then $r-c+1=u+3$ satisfies the stronger transversality condition, and $N=2u+2$, independent of $c$. Increase $r$ by a fixed constant if necessary to ensure the desired dimension for Lefschetz. Choose $a_{\rm sp}$ initially so large that even the bound obtained by putting $c=1$ gives the required inequality for $n=n_0$. Higher multidegrees still generate the ideal after taking sufficiently many sections. Any increase in their number raises $c$ and $r$ equally. Finally increase $b$ to keep $K_Y$ ample. The standard virtual class of Behrend and Fantechi lies in the Chow group in the virtual dimension \cite{BF,FP}. That group in negative dimension is zero.
\end{proof}

This construction places any specified positive-dimensional parameter scheme inside an evaluation problem of negative virtual dimension. For example, take $W$ to be a smooth curve and $Q$ a form nonvanishing at a given point. The nearby conics move in a genuine curve of marked maps. Integrating against the virtual class still gives zero in the stated class with two markings. The observed discrepancy is between actual and virtual dimension; it does not identify the obstruction theory of $W$ with a specified perfect obstruction theory on $W$.

\begin{proposition}[Ambient Brauer group]\label{p:brauer}
For the constructed $Y$ with $\dim Y\ge4$, the geometric Brauer group is zero, and $\Br(Y)=\Br(\QQ)$ via the structure morphism.
\end{proposition}
\begin{proof}
Weak Lefschetz gives isomorphisms on integral cohomology in degrees one and two, and on degree-two cohomology with $\ZZ/n$ coefficients. The integral group in degree two is free on the restrictions of ambient hyperplane classes. In characteristic zero the exponential sequence and the Hodge decomposition give $\Pic(Y_{\CC})$ freely on those classes: $H^1(\OO)=0$ since $H^1(Y,\CC)=0$, and all integral degree-two classes already come from line bundles. The same geometric Picard statement over $\overline\QQ$ follows by base change for the Picard scheme, or by injectivity after algebraically closed extension and the explicit generators. By the étale Kummer sequence the geometric $n$-torsion in the Brauer group vanishes, as the hyperplane Kummer classes span $H^2_{\mathrm{\acute et}}(Y_{\overline\QQ},\mu_n)$ by comparison. The cohomological Brauer group here is torsion. In Hochschild--Serre the group $H^1(\QQ,\Pic Y_{\overline\QQ})$ vanishes: a continuous homomorphism from a profinite group to a discrete free abelian group has finite, hence zero, image. The rational axis point splits the pullback from $\Br(\QQ)$, proving the equality.
\end{proof}

\begin{proposition}[Minimal degree for prescribed fibres]\label{p:minimal}
For two distinct geometric marked points of a projective target in a fixed very ample embedding, the degree-one evaluation fibre is empty or a single reduced point. Relatively over a family of ordered distinct marks it is the closed condition that their spanning line lie in the target. In particular a length-two scheme over a field cannot occur in degree one.
\end{proposition}
\begin{proof}
There is one positive component. Any contracted tree would have at most one attaching edge and at most one mark, contradicting the special-point inequality of Lemma~\ref{l:positive}. The degree-one component embeds as a line. In families its span is recovered from the rank-two pushforward of the hyperplane bundle. The marked sections determine two line subbundles whose sum is rank two locally, by distinctness on every geometric fibre. Their span therefore equals the unique possible image line bundle in the ambient projective bundle. Its line family is flat and the map to it is an isomorphism by the finite-immersion and equal-fibre arguments above. In local coordinates restrict a set of generators of the target ideal to that line, viewed as binary forms. Vanishing of all coefficients is a closed condition on the marks. For constant marks over a field these coefficients are constants, so the resulting scheme is either empty or the base field's spectrum. A connected degree-zero map cannot hit two distinct points. This proves optimality of degree two for Theorem~\ref{t:main}.
\end{proof}

\begin{example}[An empty fibre on a target with rational points]
Let $W=\varnothing$. As equations for its direction ideal take all the coordinates $Z_j$. They force the spatial slice to consist of the two axes with $XY=0$. The ambient smoothing still has both rational points. There is no conic through them over any extension. This example tests the quantifier over all maps: embedding the empty parameter scheme into a larger nonempty moduli space would establish nothing about its evaluation problem.
\end{example}

\section{Families of equations on one target}\label{s:uniform}
The quantifier on the target in Theorem~\ref{t:main} matters when using it for a decision problem. We give two forms in which $Y$ is fixed before the instance is known.

\begin{theorem}[All systems of a fixed format]\label{t:format}
Fix $m$, a list of positive degrees $e_1,\ldots,e_s$, and a quadratic form $Q$. There is one smooth polarized $Y$ as in Theorem~\ref{t:main} with the following property. Over any characteristic-zero extension of $\QQ$, specifying the coefficients of $s$ homogeneous equations of these degrees determines two marked points on $Y$. Their entire degree-two evaluation scheme is the common zero scheme in $\PP^m$. The assignment is algebraic in the coefficients, includes the zero equations, and is compatible with coefficient specialization over rings.
\end{theorem}
\begin{proof}
Let $N_i=\binom{m+e_i}{m}$ and use one factor $\PP^{N_i}$ with coordinates $[a_{i,*}:a_{i,\alpha}]_{|\alpha|=e_i}$. The extra coordinate permits an affine chart containing every coefficient vector, including zero. In the product with $\PP^m$ impose
\[
                        \sum_{|\alpha|=e_i}a_{i,\alpha}Z^\alpha=0
                       \qquad(1\le i\le s).
\]
These are global multihomogeneous equations, including along the complement of the coefficient chart. Apply the relative theorem with their common zero scheme as $W$. The coefficient chart is obtained by setting all $a_{i,*}=1$. Base change to any tuple of coefficients gives the stated scheme even if its dimension or Hilbert polynomial jumps. A zero equation imposes the zero ideal on that fibre. The fixed quadratic form enters only in the universal conic equation.
\end{proof}

For a homogeneous ideal given by generators of degrees at most $e$, one can group coefficients by their actual degrees and pad with zero equations. An alternative is to homogenize each generator to the same degree by multiplying it by every monomial of the complementary degree. On each chart, at least one such monomial is invertible in the corresponding line bundle trivialization. Thus the new list generates precisely the original ideal sheaf and gives the same scheme, over parameter rings as well as over fields. Multiplication by just one coordinate could insert an unwanted hyperplane component. The complete list of multipliers prevents that effect.

\begin{corollary}[Bounded Hilbert data]\label{c:hilbert}
Fix an ambient $\PP^m$ and a Hilbert polynomial $P$. One target and two varying points suffice for every member of the projective Hilbert scheme $\mathrm{Hilb}^P(\PP^m)$, with its tautological families after arbitrary base change.
\end{corollary}
\begin{proof}
Embed the projective Hilbert scheme $D$ in a projective space $B$. Its universal closed subscheme in $D\times\PP^m$ is also closed in $B\times\PP^m$. Use it for $W$ in the relative theorem, then restrict to $D$. Composition with the closed immersion preserves the original scheme structure. This also treats nonreduced components of the parameter scheme: the universal property imposes no reducedness on test bases. Projectivity and the existence of a universal embedded family are the classical Hilbert scheme theorem \cite{FGA}.
\end{proof}

A general projective morphism $W\to D$ with specified relative embedding in $D\times\PP^m$ and projective $D$ is treated in exactly this way. When $D$ is quasi-projective, take its locally closed embedding into a projective space and close $W$ over the closure of $D$. Restricting to $D$ recovers the original family. This follows from the definition of scheme-theoretic closure as the kernel of the restriction to the open, applied on the closure of $D$. Extra fibres over parameters outside $D$ play no role. In particular one may feed a nonflat projective morphism into the theorem. The result refers to a possibly nonflat evaluation morphism; the universal \emph{domain} over its representing $W$ remains flat.

\begin{proposition}[Finite collections]\label{p:labels}
Any finite list of projective families as above can be realized on the same smooth simply connected canonically polarized variety and using the same very ample embedding. Each may be equipped with its own quadratic form on its original direction coordinates.
\end{proposition}
\begin{proof}
Place the compactified parameter spaces into disjoint rationally labelled slices of a product of projective spaces. One may use a new $\PP^1$ with distinct rational points $\lambda_i$ as labels, embed all parameter spaces into one common projective space, and take the closed disjoint union of their graphs over the $\lambda_i$. Embed the respective direction spaces in disjoint coordinate blocks of a common $\PP^m$. Extend the individual forms $Q_i$ by taking $Q$ block diagonal with restrictions $Q_i$. Let $W$ be the disjoint union of the embedded projective families. Disjoint closed immersions on these parameter slices realize a closed immersion of the disjoint union. Apply Theorem~\ref{t:relative}. The endpoints on each labelled slice are exactly its two axis sections. Intersections or specializations in the common compactification cannot identify different labels since the points $\lambda_i$ are distinct and closed.
\end{proof}

\subsection{Which changes of input are respected?}
For a morphism $D'\to D$ of parameters the identification of evaluation fibres is functorial, because it is an isomorphism of representing schemes over $D$. An isomorphism of embedded witness families carrying one quadratic section to the other up to a square change of local generator identifies the displayed conic families. An arbitrary isomorphism of abstract schemes always identifies the corresponding parameter schemes, but need not preserve which conics are singular. Remembering the quadratic section records that additional information. Nor is a fixed choice of ambient target part of a canonical construction on all abstract schemes. The extensions defining a smooth complete intersection were chosen from an open parameter space. Changing them can change the target while leaving the entire specified evaluation square unchanged.

The proof can be made effective from equations over $\QQ$. Projective ideal sheaf generation in a common multidegree can be found either by saturation and regularity bounds or by starting with the given finite list and multiplying by all complementary monomials. Enumerate rational choices of extensions in the specified affine space. For each prefix check by elimination on the finitely many standard charts that the common zero scheme and the rank-deficient Jacobian locus have empty intersection. Emptiness over the algebraic closure is decidable by Gröbner bases. The open set proved nonempty in Section~\ref{s:smooth} contains a rational point, so this search terminates. Testing regularity at geometric points over $\QQ$ is sufficient here; no claim of a polynomial bound on this construction is required. Once the target has been chosen for a fixed format, sending binary coefficients to the marks involves only fixed-degree coordinate products.

\section{Infinitesimal witnesses and marked nodes}\label{s:jets}
Let $k$ be an extension of $\QQ$ and let $w$ be a $k$-point of the input scheme. Write $[f_w]$ for its marked conic. The evaluation identification induces an isomorphism
\[
  \widehat{\OO}_{W_k,w}
       \ \longrightarrow\
  \widehat{\OO}_{\cE_k,[f_w]},
\]
where $\cE$ denotes the specified evaluation scheme; the arrow displayed is the pullback along the inverse identification. If a parameter $a$ is held fixed, both sides are taken in the corresponding fibre. If the input $a$ is allowed to vary, both sides are relative families over the parameter base. These two local rings can differ even in embedding dimension.

\begin{proposition}[Deformations with fixed evaluations]\label{p:artin}
Let $R$ be a local Artinian $k$-algebra with residue field $k$. Deformations of $[f_w]$ with its two fixed evaluations to $R$, up to isomorphism restricting to the given point, are naturally in bijection with local $k$-algebra homomorphisms $\widehat{\OO}_{W_a,w}\to R$. They have trivial automorphism groups. In particular their Zariski tangent space has dimension $\dim_km_w/m_w^2$ (for $w$ rational over $k$).
\end{proposition}
\begin{proof}
A local Artinian ring with the given residue field has one underlying point and nilpotent maximal ideal. A morphism from its spectrum with special value $w$ factors through every open neighbourhood of $w$ and is equivalent to a local homomorphism from the local ring. Since the target maximal ideal is nilpotent, the homomorphism factors through some finite quotient by a power of $m_w$, giving equivalently the map from the completion. Apply the inverse of Section~\ref{s:equations}; the image is a closed immersion of the domain and admits no nonidentity automorphism over $R$. Taking $R=k[\epsilon]/(\epsilon^2)$ identifies this set with the dual of $m_w/m_w^2$.
\end{proof}

\begin{example}[First-order parameters with a prescribed obstruction order]
For fixed $l\ge2$ take
\[
       W=\Spec k[u,v]/(v^2,u^l,uv).
\]
Over $k=\QQ$ this is directly an input, and over extensions the same example is obtained by base change. Embed it in the affine chart of $\PP^2$ by $[1:u:v]$ and close it by the same homogeneous relations on the last two coordinates. At infinity the homogeneous relations have no geometric solution. The open affine chart therefore covers the whole projective scheme. Use $Q=Z_0^2$. At its only geometric conic the tangent has dimension two. Over $k[t]/(t^l)$ the family $u=t,v=0$ exists. A lift to $k[t]/(t^{l+1})$ agreeing on the quotient would have $u=t+ct^l$, whose $l$th power is $t^l$ modulo $t^{l+1}$, hence cannot exist. In the $v$-direction a nonzero tangent already fails to lift in order three, since $(t+ct^2)^2=t^2\bmod t^3$. All domains in this example are smooth, even over these Artinian rings. The obstruction comes from deforming the image in the fixed target through the marks.
\end{example}

\begin{example}[A nodal conic with prescribed contact]
Take a parameter $t$ in an affine chart of $\PP^1$, and the witness family consisting of the graph of $[1:t^l]$ in the direction line. Its projective closure is a graph on all of $\PP^1$ via the degree-$l$ power map. For $Q=Z_0Z_1$ the node in the conic at $t=0$ has local equation $xy=t^l$. The relative singular scheme is supported on the closed subscheme $t^l=0$. In the completed total space at the node the ring is $k[[x,y,t]]/(xy-t^l)$. For $l=1$ the total space is regular although the central fibre has a node; for $l\ge2$ the total space is singular at that point by the Jacobian criterion. In either case the evaluation scheme over the parameter line is a section, hence smooth over the line. This example distinguishes a singular universal domain from a singular moduli space.
\end{example}

\begin{proposition}[Prescribed singular-domain subscheme on an affine chart]\label{p:cut}
Let $V$ be an affine scheme of finite type over $\QQ$ and $g$ a regular function on it. There is an open of a degree-two evaluation scheme identified with $V$ in which the image of the relative singular subscheme of the universal domain is the closed subscheme $V(g)$. This includes a nonreduced principal subscheme and the case in which $g$ is a zero divisor.
\end{proposition}
\begin{proof}
Embed $V$ in affine space with $g$ among its coordinates by adjoining its graph. Close the embedded scheme in projective space with homogenizing coordinate $Z_0$, and use $Q=Z_0Z_g$. On the chart $Z_0=1$ the universal node has equation $xy=g$, and the differential presentation gives the image ideal $(g)$. Taking the closure commutes with restriction to the given affine chart. The completion and singular-domain assertions can thus be combined on the same open for any input system.
\end{proof}

If $W$ is projective and $D$ is cut out by a section of the square of the direction line bundle which is the restriction of a quadratic form, the same proof realizes $D$ globally. The hypothesis about the restriction map is explicit. A general effective Cartier divisor on a projective variety need not have a line bundle with a square root. There is no need for such a hypothesis on the affine chart of Proposition~\ref{p:cut}.

\subsection{A calculation of jets}
For $W=\Spec k[z]/(z^l)$ and $R_j=k[t]/(t^j)$ with $k$ finite of size $q$ in a good integral model, the possible values of $z$ are exactly the multiples of $t^{\lceil j/l\rceil}$. Indeed the first nonzero coefficient of an element in order $d$ has nonzero $l$th power in the field. Its $l$th power vanishes in $R_j$ exactly when $ld\ge j$. Thus the number of maps is
\[
                          q^{j-\lceil j/l\rceil}.
\]
The identical formula over a characteristic-zero field describes an affine space of that dimension as the set of coefficient choices over the field. It does not identify the full representing jet scheme with a reduced affine space: polynomial conditions on leading coefficients can retain nilpotents over test rings. Taking $j=1$ gives a single point for every $l$; taking increasing $j$ distinguishes all the lengths. For the finite-field assertion one can either use the spatial equations directly or spread out the smooth complete intersection as explained below.

\section{Heights of equations, witnesses, and maps}\label{s:height}
For a rational projective point $v$ let $h(v)$ be the logarithm of the largest absolute coordinate in a primitive integral representative. For an affine tuple $t=(t_i)$ use $h(t)=h([1:t_1:\cdots:t_s])$. The base of the logarithm changes only the constants in the estimates. We write $\ll$ and $\asymp$ with constants fixed once the family and the embedding have been chosen. All estimates in this section are uniform in the rational input and the individual rational witness.

We use three elementary height estimates. For a fixed-degree homogeneous polynomial tuple with fixed rational coefficients, evaluation at $v$ has height at most $d h(v)+O(1)$ at points where the tuple is defined. To see this, clear the fixed coefficient denominators and evaluate on primitive integral coordinates. Before cancelling a common divisor the coordinates are bounded by a fixed constant times the maximum input coordinate to the power $d$. For a multihomogeneous tuple, replace $d h(v)$ by the sum of the degrees times the respective heights. Finally a fixed finite list of rational coordinate functions gives the same kind of bound on its domain. Use multihomogeneous expressions with a common denominator, regard the output as a projective tuple, and apply the first estimate. These bounds include the cost of a common denominator for the entire output tuple.

\subsection{Coefficient height}
A smooth split conic with two distinct rational marked points has an isomorphism of its domain with $\PP^1$ carrying $[1:0],[0:1]$ to those points. In the fixed product embedding its map is given by a basepoint-free tuple of homogeneous binary quadrics. Its coefficient vector is a rational projective point, since the common scalar of the quadrics is immaterial. The height of the conic as a marked map is the minimum of this height over all such parametrizations. Existence of the minimum follows from discreteness of the possible positive integral coefficient maxima. The residual reparametrizations fixing both marks are the scalings in $\mathbb G_m$. We will prove lower bounds valid even before minimizing.

\begin{lemma}[Recovering a direction with bounded height]\label{l:coheight}
Over a fixed affine chart of the base, let $a$ be its tuple and let $b$ be a direction of a smooth rational conic in the constructed evaluation family. Uniformly on that chart,
\[
               1+h_{\rm map}\ \asymp\ 1+h(a)+h(b)
\]
for the minimum coefficient height of this particular conic. The estimate also holds with finitely many projective charts on the parameter space, interpreting $h(a)$ as the sum of heights of its factors.
\end{lemma}
\begin{proof}
Choose $b_j\ne0$ and normalize $b_j=1$. The other coordinates, as an affine tuple in this chart, have height $h(b)$. Put $c=Q(b)\ne0$. A parametrization with the required marks is
\[
 [s:t]\ \longmapsto\
              [s^2:c t^2:b_0st:\cdots:b_m st].
\]
It has no common zero and satisfies $XY=Q(Z)$. The degree of its closed image is two by Lemma~\ref{l:positive}. Adjoin the constant coordinates of the label and auxiliary factor via the product embedding. This multiplies entries by fixed-degree monomials of a representative of each constant parameter. Consequently the coefficient height is at most a fixed multiple of $1+h(a)+h(b)$. There are only finitely many direction charts.

For the reverse estimate start from any binary quadrics representing a parametrization. In product coordinates, Segre projection onto a constant factor is given on a finite cover by fixed coordinate ratios. For a Veronese-embedded constant factor the inverse is also given by such ratios on the standard charts. Evaluate the map at $[1:0]$ to recover $a$, bounding its height by $O(1+h_{\rm coeff})$. To recover $b$ use a parameter value outside the zeros of a nonzero $Z_j$ coordinate after undoing the constant Segre factors. Of the three fixed values $[1:0],[0:1],[1:1]$ at least one works since a nonzero binary quadric cannot vanish at three distinct points. In fact $[1:1]$ always works for parametrizations with the two marks standardized, because the only points with all $Z$ zero are the axes. At the recovered image the tuple of all $Z$'s is proportional to $b$. Evaluating at a fixed parameter and taking any of finitely many coordinate slices costs $O(1+h_{\rm coeff})$. This gives the lower bound uniformly over parametrizations. The product embedding here is the actual Segre--Veronese embedding of the ambient factors, so projection by fixed coordinate slices is legitimate even if the restricted linear series on $Y$ is incomplete.
\end{proof}

For the nodal conic there are several possible conventions for coefficient height on its components. We avoid this issue in the numerical theorem by constructing a projective family in which every rational marked map is smooth. The following compactification will give the stronger fact that all rational directions over the chosen chart have a designated nonzero coordinate. It preserves the order of growth of minimum height, a feature not implied by equality of the existence sets.

\section{A height-controlled projective compactification}\label{s:compact}
Let $V\subset U\times\AA^s$ be closed over a rational affine chart $U$ of a projective parameter space $B$. Write $u$ for its parameter and $w$ for its affine witness tuple. The following assertion only concerns $\QQ$-points. We make no claim of a proper isomorphism to the original affine scheme.
\begin{theorem}\label{t:compact}
There is a closed $W\subset B\times\PP^M$ with a rational decoding map such that over every rational $u\in U$:
\begin{enumerate}
\item every $b\in W_u(\QQ)$ lies in the domain of decoding, and its decoded $w$ lies in $V_u(\QQ)$;
\item each $w\in V_u(\QQ)$ has a rational lift $b$;
\item the lift can be chosen with $h(b)\ll 1+h(w)$, and every lift satisfies $h(w)\ll 1+h(b)$.
\end{enumerate}
In particular the heights in (3) do not require a height estimate on $u$.
\end{theorem}
\begin{proof}
Use new affine coordinates $z,t=(t_1,\ldots,t_s),c=(c_1,\ldots,c_4)$ and the equation
\begin{equation}\label{eq:ball}
       \sum_i t_i^2+z^2+\sum_j c_j^2=1 .
\end{equation}
In the equations for $V$ make the substitution $w=t/(1-2z^2)$, clearing denominators separately in each equation. Homogenize these equations and \eqref{eq:ball} in the witness coordinates using a common new coordinate $b_0$, with parameters left in $U$. Extend projectively over $B$ by closing that scheme, or homogenize in the base coordinates and restrict to the original chart. At $b_0=0$ the sum of the squares of all remaining coordinates is zero. There is no such rational projective point. In the affine chart $b_0=1$, $1-2z^2$ is nonzero over $\QQ$. Thus all rational points decode, and after division by the cleared powers the original equations hold. Polynomial height estimates applied to the fixed decoding map give $h(w)\ll 1+h(b)$.

For the other direction let $H=\max(2,\exp h(w))$. Each real coordinate of $w$ has absolute value at most $H$. Choose a dyadic denominator $D$ with
\[
            32(s+1)H\le D<64(s+1)H ,
\qquad z=\lfloor D/\sqrt 2\rfloor/D .
\]
Then $0< 1-2z^2\le 3/D$, because the two real factors $1/\sqrt2-z$ and $1/\sqrt2+z$ are bounded respectively by $1/D$ and $\sqrt2$. Put $t=(1-2z^2)w$. We have $z^2\le1/2$ and $\sum_i t_i^2\le 9s H^2/D^2<1/4$. The remainder $R=1-z^2-\sum_i t_i^2$ is positive. If $R=A/C$ in lowest terms, Lagrange's four-square theorem gives integers $b_j'$ with $\sum_j(b_j')^2=AC$. Taking $c_j=b_j'/C$ realizes \eqref{eq:ball}. The numbers $z,t_i$ have joint height $O_s(1+h(w))$ by the first estimates of Section~\ref{s:height}, as $\log D\ll_s1+h(w)$. The rational $R$ has the same bound. Each $|b_j'|\le\sqrt{AC}$, so the tuple $c$ also has this height bound. Combining a fixed number of tuples increases height by at most their summed heights plus a fixed constant. This proves the lift estimate.
\end{proof}

Over a real number field the assertion that the denominator never vanishes may fail if $\sqrt2$ belongs to the field. At a local field nontrivial zeros of the homogeneous sum of squares can also appear at infinity. Our applications to avoidance of rational boundary fibres use exactly the field $\QQ$. Later local assertions will use independently supplied local witnesses. We shall also construct integral affine families for which smoothness at small residue characteristics holds directly.

\begin{corollary}[Minimum-height transfer]\label{c:minheight}
There is a fixed smooth simply connected projective target for the chosen $V$ such that all rational degree-two maps through the marked pair at any $u\in U(\QQ)$ are smooth. They exist precisely when $V_u(\QQ)$ is nonempty. On the nonempty locus their minimum coefficient height satisfies
\[
  1+h_{\min}(u)\ \asymp\
     1+h(u)+\min_{w\in V_u(\QQ)}h(w).
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{t:relative} to the compactification with $Q=Z_0^2$, where $Z_0=b_0$. All rational witnesses have $b_0\ne0$. Lemma~\ref{l:coheight} and the two comparisons in Theorem~\ref{t:compact} give both inequalities. Constants are independent of the witness attaining the minimum. When $V$ is empty on a fibre, compactification adds no rational solution, so the proper evaluation fibre has no rational point there either.
\end{proof}

\subsection{Two uses of compactness}
There are two compact objects in this argument. The unit sphere in \eqref{eq:ball} bounds the real sizes of its coordinates and removes rational points at infinity. Projectivity of the moduli space makes the resulting fibre a proper arithmetic object. Neither compactness bounds the denominator of a rational point. A sequence of rational points very near $1/\sqrt2$ has unbounded height while staying in a bounded real interval. This is precisely how witnesses of large size can be encoded without creating an extra rational point when taking projective closure. The dyadic choice makes quantitative the amount of approximation actually needed. The proof uses no ineffective Diophantine approximation constant.

\section{A fixed elliptic curve and its dyadic filtration}\label{s:elliptic}
We now construct the affine witnesses to which Corollary~\ref{c:minheight} will be applied. The only external Mordell--Weil calculation in this construction is
\[
 E:\ y^2+y=x^3-x,\qquad E(\QQ)=\ZZ P,\quad P=(0,0).
\]
This is the curve $37\mathrm a1$. The torsion is trivial and the displayed generator is primitive \cite{E37}. We use the standard good-reduction formal group and canonical height with the normalization
\begin{equation}\label{eq:nt}
              |h(x(R))-2\widehat h(R)|\le C_E,\qquad
              \widehat h(jR)=j^2\widehat h(R).
\end{equation}
The comparison is for affine points $R$ and the constant depends only on the fixed Weierstrass equation. These properties and positivity on nontorsion points are the canonical-height theorem \cite{Silverman}. We do not use a conjectural rank or an analytic approximation to the height of the generator.

\subsection{Explicit equations for a localization}
Write $\ZZ_{(2)}=\{a/b\in\QQ:b\text{ odd in lowest terms}\}$. We need existential polynomial equations defining this condition on two auxiliary variables, and an upper bound for the heights of their witnesses. Let $\mathcal S(q)$ mean that $q$ is a sum of three rational squares.

\begin{lemma}\label{l:3square}
For $t\in\QQ$ the condition $t\in\ZZ_{(2)}$ is equivalent to
\[
       \mathcal S(7t^2+8)\quad\text{or}\quad
       \mathcal S(7(t+1)^2+8).
\]
In a successful branch the squares may be chosen with joint logarithmic height $O(1+h(t))$.
\end{lemma}
\begin{proof}
For a positive rational $q$ the three-square theorem says that $q$ fails to be represented precisely if $v_2(q)$ is even and its odd dyadic unit is $7$ modulo $8$. To deduce this version from the integer theorem, write $q=A/B$ in lowest terms. Then $qB^2=AB$ has the same dyadic square class, and any integer representation of $AB$ yields a rational one of $q$. Conversely a rational representation, after clearing a common denominator, gives an integer representation in the same dyadic square class. The integer theorem excludes exactly the numbers $4^e(8j+7)$.

If $v_2(t)<0$, both $t$ and $t+1$ have the same negative valuation. For either argument $u$, divide $7u^2+8$ by $u^2$. The result is $7+8/u^2$, a unit congruent to $7$ modulo $8$. Both candidates fail. If $t$ is integral at two, one of the two arguments $u$ is even in $\ZZ_2$. When $v_2(u)=1$, write $u=2v$ with $v$ a unit. Then $7u^2+8=4(7v^2+2)$ with $7v^2+2\equiv1\bmod8$. When $v_2(u)\ge2$, the valuation of $7u^2+8$ is three, as it is when $u=0$. These cases all admit representations. Finally, for a successful $A/B>0$, each of the three integers representing $AB$ is bounded in magnitude by $\sqrt{AB}$. Divide by $B$ and use $h(7u^2+8)=O(1+h(t))$. This proves the height assertion.
\end{proof}

A finite disjunction of polynomial equations over $\QQ$ can be implemented by their product being zero. Here one can use separate triples of variables for the two expressions, take the product of the two differences, and put zero in the unused triple. This construction matters for height: existence of some existential definition of $\ZZ_{(2)}$ would not automatically bound the height of a defining certificate.

\subsection{Points in the formal group}
For a nonzero parameter $a\in\QQ$ impose the Weierstrass equation, the two linear identities in auxiliary variables
\begin{equation}\label{eq:witness}
              2xr=1,\qquad x+ays=0,
\end{equation}
and the requirements $r,s\in\ZZ_{(2)}$ implemented above. The first identity makes $x$ nonzero and forces $v_2(x)\le-1$. Consequently $y$ is nonzero. In this range the affine point reduces to the identity of the elliptic curve at $2$. Indeed in the Weierstrass equation the terms of least valuation on the two sides give $2v_2(y)=3v_2(x)$, so $v_2(x)=-2d$ and $v_2(y)=-3d$ for some $d\ge1$. In projective Weierstrass coordinates rescale $[x:y:1]$ to make its middle coordinate a unit; it reduces to $[0:1:0]$. Conversely a nonidentity rational point reducing to that point has negative $x$-valuation by good reduction and the affine chart description. Its formal parameter is $z=-x/y$ and $v_2(z)=d$. In particular $r=1/(2x)$ is integral at $2$ at every such point. The second identity then gives $s=z/a$. It is integral at $2$ exactly when $d\ge v_2(a)$. Thus the feasible elliptic points are precisely
\[
             R\in E(\QQ)\setminus\{O\},
             \qquad R\in E_{\max(1,v_2(a))}(\QQ_2),
\]
where $E_j$ consists of $O$ and all kernel-of-reduction points with $v_2(z)\ge j$.

The special fibre at $2$ has five points: $x=0,1$ each gives $y=0,1$, and there is the point at infinity. The discriminant of the equation is $37$, so reduction is good. The reduction of $P$ is a nonidentity point in a group of prime order. Hence the kernel on $\ZZ P$ is $5\ZZ P$. The following entries of the group law identify its next step:
\[
\begin{array}{c|c|c}
j & x(jP)&y(jP)\\ \hline
 2&1&0\\
 3&-1&-1\\
 4&2&-3\\
 5&1/4&-5/8\\
10&161/16&-2065/64 .
\end{array}
\]
For verification, a line through points with abscissae $x_1,x_2$ and slope $l$ cuts out a third abscissa $l^2-x_1-x_2$; reflection sends $y$ to $-1-y$. A tangent at $(x,y)$ has slope $(3x^2-1)/(2y+1)$. These formulas generate the table. In particular $z(5P)=2/5$ and $z(10P)=92/295$, of valuations one and two respectively.

\begin{lemma}\label{l:depth}
For $j\ne0$,
\[
                v_2\big(z(10jP)\big)=2+v_2(j).
\]
The rational points in $E_2$ are exactly $10\ZZ P$.
\end{lemma}
\begin{proof}
The formal group law at good reduction has integral coefficients, with linear part $X+Y$. Consequently $[m](z)=mz+\sum_{i\ge2}a_i z^i$ with integral coefficients for each integer $m$, including negative integers via the inverse series. For an odd $m$ the linear term has valuation $v_2(z)$ and every other term has strictly larger valuation at any positive depth. For $m=2$ and depth $d\ge2$, the first term has valuation $d+1<2d$; all other terms have valuation at least $2d$. Doubling therefore increases depth by exactly one in that range. At depth one this strict inequality is unavailable. The explicit doubling of $5P$ handles that exceptional step. The odd multiples of $5P$ all stay at depth one; its even multiples are multiples of $10P$ and all lie at depth at least two. This proves the subgroup assertion. Iterating doubling from $10P$ and multiplying by the remaining odd part of $j$ proves the formula.
\end{proof}

In particular the smallest positive integer $m$ such that $mP$ is feasible for an input of valuation $n$ is
\begin{equation}\label{eq:index}
       m(n)=5\cdot 2^{\max(0,n-1)} .
\end{equation}
When $n\le1$, this is $5$. Otherwise the subgroup is $10\cdot 2^{n-2}\ZZ P$. This exact subgroup index is a little more precise than the height estimate. Since the canonical height is positive definite on this rank-one group, its least positive value on the feasible subgroup is exactly $m(n)^2\widehat h(P)$, attained precisely at the pair $\pm m(n)P$. The minimum in the usual coefficient-height metric can also depend on the denominators of auxiliary variables, for which we give two-sided comparison instead of an exact leading coefficient.

\section{The cost of a rational conic}\label{s:cost}
\begin{theorem}[Exact order of the least logarithmic height]\label{t:height}
There is one smooth projective simply connected canonically polarized variety over $\QQ$ with a fixed very ample embedding, and two disjoint sections over $\PP^1$, such that for each $a\in\QQ^\times$ the proper two-point degree-two fibre has a rational point, every rational point represents a smooth embedded conic, and
\[
              1+h_{\min}(a)\asymp
              1+h(a)+4^{\max(0,v_2(a))}.
\]
There are no rational marked maps in this degree over the label $a=0$. No fibre in this construction admits a degree-one map through the two marks.
\end{theorem}
\begin{proof}
Use the fixed affine system \eqref{eq:witness} and Lemma~\ref{l:3square} in Corollary~\ref{c:minheight}. Let $n=v_2(a)$. At any successful point $R=jP$, the integer $j$ is a nonzero multiple of $m(n)$. From \eqref{eq:nt},
\[
                h(x(R))\ge 2m(n)^2\widehat h(P)-C_E .
\]
Both $x(R)$ and the label $a$ can be recovered from the encoded map with heights $O(1+h_{\rm map})$. For all sufficiently large $n$ this yields the required lower bound; bounded values of the exponential term are absorbed by the $1$ on the left. The sum of the two lower bounds is at most twice their maximum.

Conversely take $R=m(n)P$. Its abscissa has height at most $2m(n)^2\widehat h(P)+C_E$. The identity
\[
                      (2y+1)^2=4x^3-4x+1
\]
and the elementary height estimates give $2h(y)\le3h(x)+O(1)$, using that the invertible fixed affine linear change $y\mapsto 2y+1$ changes height by $O(1)$. The coordinates $r=1/(2x)$ and $s=-x/(ay)$ have heights bounded by a constant multiple of $1+h(x)+h(a)$. Each necessary three-square certificate has this order as well. The number of coordinates in the tuple is fixed. Applying the height-controlled lift and the explicit conic parametrization proves the upper bound. At $a=0$ the second identity forces $x=0$ and the first forbids it. Compactification adds no rational witnesses there. Degree one is excluded by the axis line in the spatial equation and the weight constraint.
\end{proof}

\begin{corollary}[Explicit output length]\label{c:output}
For the labels $a=2^n$, $n\ge1$, the two endpoints have binary coordinate size $O(n)$ and every explicitly parametrized rational degree-two solution has coefficient length $\Omega(4^n)$ bits. Some solution has length $O(4^n)$ bits. In terms of multiplicative height this is $\exp(\Theta(4^n))$ for the minimum.
\end{corollary}
\begin{proof}
The endpoints are fixed-degree monomials in $[1:2^n]$ with fixed remaining coordinates, and the number of monomials is fixed. Their logarithmic height is $O(n)$. The theorem with $v_2(a)=n$ gives the lower and upper bounds on the logarithmic height of the primitive coordinate tuple. The number of its entries is fixed, so maximum coefficient bit length and total explicit binary length agree up to constants, apart from the harmless encoding of zero and signs.
\end{proof}

This is a statement about explicit coefficients. The elliptic group law computes $[2^{n-2}](10P)$ by $n-2$ doublings. A straight-line prescription of that multiple can be far smaller than the integers obtained after evaluation. The theorem measures expansion into ordinary rational coordinates. It also keeps the target fixed when $n$ varies; repeated squaring encoded by adding one new equation for each bit would be a different family.

\subsection{How often large solutions occur}
The exact dependence on the valuation makes it possible to compute a distributional consequence without sampling individual elliptic points. Let $A_m$ be uniform on $\{1,\ldots,2^m\}$ and let $L(a)=1+h_{\min}(a)$. For each fixed real $s>0$ one has, as $m$ grows,
\begin{equation}\label{eq:moments}
 \mathbb E(L(A_m)^s)\asymp_s
 \begin{cases}
  m^s,&0<s<1/2,\\
  m,&s=1/2,\\
  2^{(2s-1)m},&s>1/2 .
 \end{cases}
\end{equation}
In particular the mean logarithmic output length has order $2^m$, whereas a median has order $m$.

\begin{proof}
Exactly $2^{m-j-1}$ of the input integers have valuation $j$ for $0\le j<m$. The single remaining integer has valuation $m$. For nonnegative $u,v$ the expression $(u+v)^s$ is bounded above and below by constant multiples of $u^s+v^s$, depending only on $s$. By Theorem~\ref{t:height} it suffices to compute the two contributions from $1+h(a)$ and $4^{v_2(a)}$. The first has moment comparable to $m^s$ since at least half the integers have logarithm comparable with $m$. The second moment contribution is exactly
\[
                \tfrac12\sum_{j=0}^{m-1}2^{(2s-1)j}
                   +2^{(2s-1)m}.
\]
This geometric progression is bounded when $2s<1$, has order $m$ at equality, and has the displayed exponential order when $2s>1$. For the median upper bound, at least three quarters of the labels have valuation at most one when $m\ge2$, giving $L(a)\ll m$ there. For the lower bound more than half the labels have $a\ge2^{m-2}$ and hence $L(a)\gg m$ for $m$ large. This yields the median assertion without specifying a convention for a tie at probability $1/2$.
\end{proof}

A further contrast occurs along odd rational denominators. Inputs $a=1/2^n$ have the same projective height as $2^n$ but $v_2(a)=-n$. Their minimum coefficient length has order $n+1$. The marked parameter space and its ordinary height are the same in these two tests. It is the direction of the dyadic valuation that decides the growth of the feasible Mordell--Weil subgroup.

\section{Finite fibres and the field of definition of a conic}\label{s:finite}
Let $W$ be finite over a characteristic-zero field $k$. Choose an embedding in the affine chart of a projective space over $k$. For a finite $k$-algebra $A$, one construction is to choose finitely many algebra generators, giving a closed immersion $\Spec A\to\AA^m_k$. The composite with $\AA^m\subset\PP^m$ is proper because the source is finite over $k$ and the target separated. Its image is therefore closed and the immersion is a closed immersion. Hence $Z_0$ is nonzero everywhere on $W$. With $Q=Z_0^2$ the conic family is smooth over all of $W$, over all field extensions, and even over nonreduced test schemes. In this chart the universal conic is a trivial $\PP^1$-bundle with two constant sections: its embedding depends on the coordinates of $W$.

Write the reduced finite algebra as $\prod_i K_i$. A point over a field $L/k$ amounts to one choice of $i$ and one $k$-embedding $K_i\hookrightarrow L$. Indeed nilpotents map to zero, and the images of primitive orthogonal idempotents in a field consist of a single one and zeros. The full scheme still detects nilpotents on tests with nilpotents. Thus the least finite extension degree of a marked conic on a nonempty finite reduced fibre is
\[
                              \min_i [K_i:k].
\]
This numerical invariant forgets which of two nonisomorphic fields of that degree supplies a point. The local comparison below retains the fields themselves.

\begin{proposition}[Degrees and zero-cycles]\label{p:index}
For any nonempty finite list of positive integers $d_i$, there is a degree-two evaluation fibre on a target as in Theorem~\ref{t:main} whose closed point degrees are exactly the members of the list, with repetitions allowed. Its index is $\gcd_i d_i$, and its possible degrees of effective zero-cycles are the additive monoid generated by the $d_i$. All its geometric conics are smooth.
\end{proposition}
\begin{proof}
For $d_i>1$ use the field obtained by adjoining a root of $X^{d_i}-2$, irreducible by Eisenstein at two. For $d_i=1$ use $\QQ$. Take the disjoint union of their spectra and the finite-scheme embedding above. The free abelian group on its closed points maps to $\ZZ$ by the indicated degrees. Its image on cycles and on effective cycles gives the two formulas. Transport through the scheme isomorphism preserves residues at closed points. Thus for example degrees $2$ and $3$ give index one but neither a degree-one effective cycle nor a rational conic.
\end{proof}

In the definition of the index, negative coefficients in the zero-cycle are allowed. For the example just given, subtracting a degree-two point from a degree-three point produces degree one. It supplies no map with rational coefficients. Over a number field $L$, one must factor the tensor products $K_i\otimes_\QQ L$ before computing these degrees. Base change can split one factor without splitting another, even when the two original factors have isomorphic algebras at every completion.

\subsection{A local isomorphism at every place}
Consider the degree-eight number fields
\[
             K=\QQ(\alpha),\quad \alpha^8=-33,\qquad
             K'=\QQ(\beta),\quad \beta^8=-528 .
\]
They belong to the family studied by de Smit and Perlis \cite{deSmit}. We include the local calculation since equality of zeta functions alone would be insufficient for the functorial assertion. Both defining polynomials are Eisenstein at three.

\begin{lemma}\label{l:localfields}
For every place $v$ of $\QQ$ there is an isomorphism of $\QQ_v$-algebras $K\otimes\QQ_v\simeq K'\otimes\QQ_v$. The fields $K,K'$ are not isomorphic as $\QQ$-algebras.
\end{lemma}
\begin{proof}
At an odd prime $p$, among the units $2,-2,-1$ at least one is a square in $\QQ_p$. Indeed their quadratic residue symbols multiply as $\chi(-2)=\chi(-1)\chi(2)$; Hensel lifts a nonzero square root from the residue field. If $2$ or $-2$ is a square, its square root has eighth power $16$. If $-1$ is a square, choose $i^2=-1$ in $\QQ_p$ and use $(1+i)^8=16$. Multiplication of a root by this nonzero scalar gives an invertible change of variable in the two quotient algebras, including at primes where the algebras split. At the real place both polynomials have eight complex roots in four conjugate pairs, so both algebras are $\CC^4$.

At two the element $33\in1+32\ZZ_2$ is an eighth power. On $1+4\ZZ_2$ the $2$-adic logarithm and exponential give mutually inverse isomorphisms with $4\ZZ_2$; $\log(33)/8$ lies in this latter group. One may equivalently solve by successive lifting in the group of principal units. Scaling out this eighth power reduces the comparison to $T^8+1$ and $T^8+16$. The first has root $\zeta=\zeta_{16}$ generating the local cyclotomic extension of degree eight; $(T+1)^8+1$ is Eisenstein at two. Inside the extension put $s=\sqrt2=\zeta^2+\zeta^{-2}$. Then $(s\zeta)^8=-16$. Any automorphism fixing $s\zeta$ sends $s$ to $\pm s$ and $\zeta$ respectively to $\pm\zeta$ with the same sign. The automorphism sending $\zeta$ to $-\zeta$ fixes $\zeta^2+\zeta^{-2}$ and cannot have negative sign on $s$. Thus the stabilizer is trivial, so $s\zeta$ also generates the degree-eight extension.

For the global assertion put $M=\QQ(\zeta_8)$. The prime $3$ is unramified in $M$ and $T^8+33$ is Eisenstein at each prime above it. Consequently $[M(\alpha):M]=8=[K:\QQ]$, so $K$ and $M$ are linearly disjoint and $K\cap M=\QQ$. If $K$ contained a root of $T^8+528$, then, on choosing fixed complex roots, its quotient by $\alpha$ would be $\sqrt2\,\zeta_8^j$ for some $j$. This element lies in $M$ and has complex absolute value $\sqrt2$, whereas a rational real number has rational absolute value. It cannot lie in the intersection. An isomorphism $K'\to K$ would supply just such a root.
\end{proof}

\begin{theorem}[Indistinguishable local evaluation functors]\label{t:localfields}
There is one target and two labelled pairs of rational marks giving finite smooth-domain evaluation schemes $\cE,\cE'$ such that their base changes are isomorphic over every completion of every number field. Over $K$ the first has a smooth marked conic and the second has none. Thus the second has local smooth marked conics at every place of $K$ despite having no global one.
\end{theorem}
\begin{proof}
Realize $\Spec K$ and $\Spec K'$ on separate labels as in Proposition~\ref{p:labels}. For a number field $L$ and a place $w$ above $v$, tensor the local isomorphism of the lemma with $L_w$ over $\QQ_v$. This identifies the evaluation schemes, hence their point functors on all $L_w$-algebras. There is a $K$-point of $\Spec K$ furnished by the identity. A $K$-point of $\Spec K'$ would be an injection $K'\hookrightarrow K$, necessarily an isomorphism by equality of degrees. The identity point embeds into each $K_w$, and the local isomorphisms transfer it to the second scheme. All the maps it supplies have smooth domain by the embedding in the affine chart.
\end{proof}

\subsection{Integral models and finite tests}
The rings of integers $\OO_K,\OO_{K'}$ give natural finite integral models. The local algebra isomorphisms identify their completed maximal orders at every prime: integrality over $\ZZ_p$ is an intrinsic algebraic property. Hence for each prime $p$ and $j\ge1$ there is an isomorphism
\[
              \OO_K/p^j\OO_K\simeq\OO_{K'}/p^j\OO_{K'} .
\]
Let $R$ be any finite commutative ring with identity. It is a product of Artin local rings, each of prime-power characteristic. A ring map $\OO_K\to R_i$ factors through the quotient by that characteristic. Thus the two finite schemes have equal numbers of $R$-points, including when $R$ has nilpotents. For each fixed $p$ one can choose the comparison coherently in $j$ using the single isomorphism of completed orders. No global isomorphism of the orders follows. Such an isomorphism would give an isomorphism of the fraction fields.

For the evaluation models themselves fix the target, polarization, marks and spatial equations over $\QQ$, and spread the coefficients and chosen sections over $\ZZ[1/N]$. Smoothness of the complete intersection after omitting finitely many primes follows because the proper Jacobian failure schemes have empty generic fibre. Very ampleness is inherited from the same product embedding. The finitely many equalities of ideals on the standard charts extend after enlarging $N$ by clearing finitely many denominators. In particular one may take the finite witness schemes to be the localized rings of integers, since two full orders in a fixed number field agree away from their finite indices. The proof of the inverse conic functor uses projective bundles, cohomology of split genus-zero conics, flatness and Nakayama; those arguments work over this base. For geometric degree two, a map onto a line is excluded even in inseparable characteristic because the two axes require the ambient line. One can invert two throughout if using the characteristic-zero stable-map construction. The resulting ordinary embedded family over good primes has precisely the stated evaluation functor. A claim about a particular bad reduction would require specifying that model; the all-prime equality above is for the two maximal orders.

\section{Rational points and local tests on a fixed target}\label{s:ce}
A polynomial system over the integers has a computably enumerable set of solutions on integer inputs. By the Davis--Putnam--Robinson--Matiyasevich theorem every computably enumerable set is such a projection \cite{DPRM}. To transfer this universality to rational coefficients in the unknowns, one needs an arithmetic input. We state it explicitly:
\[
 \text{there is a fixed existential polynomial definition of }\ZZ
                         \text{ in }\QQ. \tag{I}\label{eq:I}
\]
Bhargava and Burungale state this theorem in \cite{BB}. The geometric realization and all the height results above are independent of (I).

\begin{theorem}[Uniform degree-two rational-point test]\label{t:ce}
Assume (I). There is one polarized target as in Theorem~\ref{t:main} and a computable family of pairs of marks, indexed by integers $a\ge0$ of bit length $O(\log(2+a))$ in the embedding, for which deciding whether the degree-two fibre has a rational point is computably enumerable complete under many-one reductions. Every rational point is a smooth embedded conic. On every input, the fibre has smooth conics over each completion, an adelic point surviving finite étale Brauer--Manin descent, and a zero-cycle of degree one. These properties hold while the geometric Brauer group of the target is zero.
\end{theorem}
\begin{proof}
Take a fixed computably enumerable complete set $S\subset\mathbb N$, for example indices of machines that halt on empty input. Regard it as a subset of $\ZZ$. DPRM over $\mathbb N$ can be used over $\ZZ$ by representing nonnegative integer witnesses as sums of four squares. There is a fixed polynomial over $\ZZ$ whose vanishing with integer parameters and witnesses expresses $a\in S$. Impose an instance of (I) on each quantified integer variable, using separate rational auxiliary variables. Finitely many polynomial equations form a closed affine family $V$ over the rational parameter line. For nonnegative integer $a$ it has a rational witness exactly when $a\in S$. Apply the compactification of Section~\ref{s:compact}.

Add disjoint constant projective witness components over the parameter base as follows:
\begin{enumerate}
\item the three spectra of $\QQ(\sqrt{13}),\QQ(\sqrt{17}),\QQ(\sqrt{221})$;
\item the spectrum of $\QQ(\sqrt[3]{2})$;
\item a fixed smooth projective variety $T_*$ over $\QQ$ with no rational point and an adelic point surviving étale Brauer--Manin descent. Poonen's threefolds supply such a variety \cite{PoonenBM}.
\end{enumerate}
Embed these families in disjoint direction subspaces. On the compactified verification family use $Q=Z_0^2$, and use the square of a nowhere-zero affine chart coordinate on the finite components. On $T_*$ any quadratic form may be used. Alternatively a sum of squares of all coordinates on every block makes every rational direction smooth; for the guaranteed local smooth witnesses it suffices to use the specified square on the finite blocks. The resulting global $Q$ is block diagonal. None of the added components has a rational point. Hence the equivalence to $a\in S$ is unchanged, and every successful rational direction is smooth. The construction uses one target for all $a$. Its sections in the ambient product have fixed coordinates apart from the label, so their bit lengths have the claimed bound. Conversely one enumerates rational directions and checks the finitely many defining equations, proving the upper computability bound.

At every completion at least one of $13,17,221$ is a square. At odd $p\nmid13\cdot17$ this follows from their quadratic characters. At $13$ use $17\equiv4\bmod13$; at $17$ use $13\equiv8^2\bmod17$. At two the unit $17$ is $1\bmod8$, and over the reals the numbers are positive. Thus every fibre has a local point on a smooth finite-component conic. The quadratic and cubic field components also give closed points of degrees two and three, hence a zero-cycle of degree $3-2=1$.

The proper inclusion $T_*\hookrightarrow\cE_a$ sends an adelic point surviving étale Brauer--Manin descent to one with the same property on the fibre. For each finite étale torsor on the fibre pull it back to $T_*$. A lift of the chosen adelic point to a twist of the pullback maps to the corresponding twist on the fibre and is orthogonal to all pulled-back Brauer classes by functoriality of the evaluation pairing. This proves the assertion even if the fibre is reducible. The argument provides an adelic point on the proper fibre; the smooth local points from the quadratic fields need not themselves form that particular descent-surviving adelic point. Finally Proposition~\ref{p:brauer} concerns the ambient target and applies independently of the components of $W$.
\end{proof}

\subsection{Why small witnesses cannot decide this family}
If a recursive function of the input bit length bounded a primitive coefficient height (or bit length) for some solution of every positive input, one could enumerate all tuples of integral coefficients up to that bound. For each, the condition of defining a morphism without basepoints is decidable by the resultant or by checking the common zeros of the binary forms. Substitute into the finitely many target equations and test the two marks. The search would decide the complete set $S$, which is impossible. This argument gives no recursive upper bound on \emph{one chosen} solution per successful input. It does not say that every increasing computable sequence of positive inputs exhibits bad height, nor does it supply a numerical rate. Theorem~\ref{t:height} instead gives an explicit rate on a wholly soluble family.

The same reduction works for a universal relation of any fixed arity by using a product of projective label factors. A tuple of integer labels still gives only two marked points: both sections depend on the entire tuple. This statement differs from requiring one independently varying mark for each input coordinate. A computable pairing function can also code the tuple by one integer, at the cost of changing the input map. No classification of unbounded-degree rational-chain equivalence is required for these fixed-degree reductions.

\section{An order-three obstruction on a marked fibre}\label{s:cubic}
The construction permits a Brauer obstruction intrinsic to the moduli fibre even though the ambient target has only constant Brauer classes. For a concrete example let $D\subset\PP^3_\QQ$ be the cubic with coordinates $[x:y:z:t]$ given by
\begin{align*}
 F={}&x^3+2x^2y+y^3+y^2z+xz^2+z^3\\
     &+t^2x-t^2y-t^2z+tyz+t^3=0 .
\end{align*}
Grechuk, Go and Eisenberg prove that $D$ is smooth and that an order-three Brauer obstruction rules out its rational points \cite[Theorem 7.1.1]{GGE}. Their proof constructs a cyclic algebra after adjoining $\sqrt{-23}$ and computes local invariants. We use their global calculation as an arithmetic input. The following local check makes clear what the obstruction distinguishes.

At a prime $p$ of good reduction, the homogeneous cubic in four variables has a nonzero zero modulo $p$ by Chevalley--Warning. Indeed the number of affine zeros is divisible by $p$ and includes zero, so cannot be one. At a smooth finite-field zero some partial derivative is nonzero, and projective Hensel lifting gives a $\QQ_p$-point. To see the projective chart condition explicitly, normalize any nonzero coordinate to one. Euler's identity at a zero implies that if all derivatives in the other coordinates vanished then the derivative in this one would vanish as well. Thus an affine chart derivative is a unit. The good-reduction test of \cite[Lemma 7.1.4]{GGE} covers primes outside $\{2,3,23,31,59,9013\}$. For the primes in that finite set the following table gives a lifting point with $x=1$:
\[
\begin{array}{r|rrr}
p&y&z&t\\\hline
2&0&1&1\\
3&0&0&1\\
23&0&0&6\\
31&0&0&20\\
59&0&1&10\\
9013&0&0&8363
\end{array}
\]
Substitution in $F$ gives zero modulo the indicated prime. For $(y,z)=(0,0)$ the chart polynomial is $1+t^2+t^3$ and its $z$-derivative is $-t^2$, nonzero for the displayed $t$. At $y=0,z=1$ the $y$-derivative is $2-t^2+t$, and the $z$-derivative is $5-t^2$. At $p=2,t=1$ both of these derivatives are zero, but the $t$-derivative is $3t^2$ at these $y,z$ and is a unit. At $p=59,t=10$ the $z$-derivative is a unit. This verifies smooth lifting also on the exceptional list. Over the reals a nonzero homogeneous odd-degree form in at least two variables has a real projective zero by continuity on the unit sphere; the cubic is smooth in characteristic zero.

Realize $W=D$ and take $Q=x^2$. The local points above at the exceptional primes give smooth marked conics. At every other place there is also a smooth point of $D$ with $x\ne0$. Indeed near any smooth local point the implicit-function theorem gives a real or $p$-adic analytic chart of dimension two. A proper algebraic divisor cannot contain a local open ball on a smooth geometrically integral variety. For example this follows from étale coordinates and the injectivity of the local ring into its completion. Thus $D\setminus V(x)$ meets the local points at each place. Nevertheless $\cE(\QQ)$ is empty. Under the scheme isomorphism $\cE\simeq D$ the Brauer class, its values at local points, and the reciprocity obstruction transport unchanged. A constant Brauer class on $Y$ restricts to a constant class on the fibre through either evaluation map and cannot supply this obstruction. This is an example with one geometrically integral fibre; the disjoint components in Theorem~\ref{t:ce} served a different purpose.

\section{Cubic fields and the smooth-domain open}\label{s:graham}
For a projective evaluation fibre it is possible that the proper scheme always has a rational point while the smooth-domain open has none. We give a family for which the two behaviours of the open occur on positive proportions of cubic fields, using an arithmetic density theorem of Graham \cite{Graham}. All the geometry and the torsion bound below are independent of that density result.

Let $E_0$ denote $19\mathrm a3$ in the equation $y^2+y=x^3+x^2+x$. On $\mathbb G_m$ with coordinate $d$ use its quadratic twist $E_d$, which after completing the square has equation
\[
                        dY^2=4x^3+4x^2+4x+1 .
\]
The smooth projective completion has its section at infinity. Let $d$ be a negative fundamental discriminant satisfying
\[
                 d\equiv-7\pmod{5928},\qquad 3\nmid h(d),
\]
where $h(d)$ is the class number of the quadratic field. In particular $d=-7$ qualifies. Graham's Theorem~1 states that for each such $d$, among non-Galois cubic fields of negative discriminant of absolute value at most $X$, there are at least $c_{d,0}X$ with rank zero and $c_{d,1}X$ with rank one for all sufficiently large $X$, with positive constants. Here and below rank means Mordell--Weil rank of $E_d$ over the cubic field.

\begin{lemma}[A uniform torsion cut]\label{l:36}
For each such $d$ and every cubic number field $L$, the group of torsion points of $E_d(L)$ is killed by $36$.
\end{lemma}
\begin{proof}
At $2$, $d\equiv1\bmod8$, so $d$ is a square locally and the twist has the same good reduction as $E_0$. There are three points over $\FF_2$: two at $x=0$ and one at infinity. The Frobenius trace is thus zero. If the two Frobenius eigenvalues have sum $a$ and product $p$, their power sums satisfy $t_0=2,t_1=a,t_j=a t_{j-1}-p t_{j-2}$. Consequently the group orders for residue degrees $1,2,3$ are $3,9,9$. Good reduction at any place above $2$ injects prime-to-$2$ torsion into the residue group, since the kernel of reduction has no prime-to-$2$ torsion. This follows from the formal multiplication law whose linear coefficient is a unit for multiplication by any odd integer. The odd part of the torsion exponent therefore divides $9$.

At $3$ the unit $d$ is $2\bmod3$. The displayed cubic model has good reduction, and counting $x=0,1,2$ gives just one affine point and the point at infinity. The trace is $2$. The same recurrence with $p=3$ gives orders $2,12,38$. At any place above $3$ the $2$-primary torsion injects into the residue group, so its exponent divides $4$. The residue degree at a place of a cubic field is at most three, with no need for an unramified assumption on that field. Combining the two bounds gives the claim.
\end{proof}

\begin{proposition}\label{p:twists}
One target realizes the projective curves $E_d$ as complete proper evaluation fibres over all $d\in\mathbb G_m$, with smooth-domain opens exactly $E_d\setminus E_d[36]$.
\end{proposition}
\begin{proof}
On the elliptic scheme over $\QQ[d,d^{-1}]$, the kernel of $[36]$ is an effective relative Cartier divisor of degree $36^2$, finite étale. Its line bundle has degree $36^2$ on every geometric elliptic fibre. By Riemann--Roch and Serre duality it has $36^2$ sections on each geometric fibre and vanishing $H^1$. It is relatively very ample, as degree at least three embeds each smooth genus-one curve; fibrewise separation and the relative closed immersion criterion give the relative embedding. Its direct image is a vector bundle. The canonical section cutting out the divisor spans a trivial line subbundle since it is nonzero on every fibre. The quotient is projective over the principal ideal domain $\QQ[d,d^{-1}]$ and thus free; lifting a basis extends the section to an entire basis. With this basis $Z_0$ is the section cutting out $E[36]$. The image in the trivial projective bundle is closed over $\mathbb G_m$. Its closure over $\PP^1$ restricts to the original family. Apply Theorem~\ref{t:relative} with $Q=Z_0^2$. Its smooth-domain criterion gives exactly the asserted open.
\end{proof}

The origin is always in the projective fibre and corresponds to a pair of lines. Thus the yes/no problem considered here asks specifically for a smooth embedded conic. In a cubic field of rank zero the entire Mordell--Weil group is torsion and the open has no point by Lemma~\ref{l:36}. In rank one the multiples of a nontorsion point outside the finite divisor give infinitely many conics. At every completion the elliptic curve has infinitely many points, since the origin is a smooth local point and the local field is nondiscrete; removing a finite subgroup cannot exhaust them. The lower bounds on the two proportions now follow precisely in Graham's ranges of fields and discriminants. This application uses the external rank distribution, without extending it to arbitrary twists or to other signatures.

\subsection{Infinitude without the density input}
There is a separate proof that infinitely many cubic fields of negative discriminant yield smooth conics for each of the indicated $d$. As a cubic in $x$ over $\QQ(Y)$ the equation above is geometrically irreducible. One way to see this is that the quadratic polynomial in $Y$ over $\overline\QQ(x)$ is irreducible: its right-hand side is a separable cubic of odd degree and so cannot be a square. Primitivity of the bivariate polynomial and Gauss's lemma give the assertion over $\overline\QQ(Y)$. The morphism given by $Y$ therefore has degree three on the elliptic curve. Hilbert irreducibility gives rational values $Y=t$ with the cubic irreducible over $\QQ$. To make the fields distinct take a finite Galois extension $M$ containing all previously obtained fields and specialize so that the cubic remains irreducible over $M$. Here is a justification of this familiar form of Hilbert irreducibility. Take the Galois closure of the compositum of $M(Y)$ and the generic splitting field over $\QQ(Y)$. Apply Hilbert irreducibility to a primitive element and avoid the branch points and denominator locus. The specialization preserves the degree of the Galois extension, hence its group and its action on the three roots, compatibly with restriction to $M$. The subgroup over $M$ acts transitively before specialization by geometric irreducibility, and therefore afterwards. This proves the required irreducibility over $M$. See \cite{Serre}.

Exclude the finitely many finite $Y$-coordinates of $36$-torsion. Each remaining point gives a smooth conic over the field of a root. The derivative $12x^2+8x+4$ is strictly positive for real $x$, hence exactly one of the three distinct roots is real. The cubic field has negative discriminant and cannot be Galois. Irreducibility over $M$ shows it is not among the previous fields.

For example $d=-7$, $t=1$ gives the monic equation $x^3+x^2+x+2=0$, irreducible by the rational-root test. Its discriminant is $-83$. The simple residue root $6\bmod13$ determines a degree-one place. To put the twist into short-coordinate arithmetic set $X=dx$, $Y'=d^2t/2$. The equation becomes
\[
                   (Y')^2=X^3+dX^2+d^2X+d^3/4 .
\]
At that place the displayed point is $(10,5)$ modulo $13$. The tangent slope is $(3X^2+2dX+d^2)/(2Y')$ and the sum formula for the abscissa subtracts $d$ as well as the old abscissae. Successive doublings give $[2](10,5)=(3,10)$, $[4](10,5)=(10,8)=-(10,5)$, and hence $[36](10,5)=(10,5)\ne O$ in the reduced group. Reduction commutes with multiplication at the good prime $13$, so this point upstairs is outside $E_d[36]$. It supplies a concrete smooth marked conic over a specified cubic field beside the asymptotic result.

\section{A linear height bound in finite flat families}\label{s:finitealg}
The growth in Theorem~\ref{t:height} uses a witness space with more than finitely many geometric possibilities. A contrasting estimate holds for fixed finite free algebras with algebraic conditions on their points. It applies in particular to a finite flat affine direction family with a chosen free basis. This section also gives a one-variable polynomial description which remains valid at parameters where the algebra acquires nilpotents.

Let $K$ be a fixed number field, let $\mathbf a$ range over $K^n$, and let $A$ be a fixed commutative unital $K[\mathbf a]$-algebra free of rank $d$ with specified basis and multiplication table. Choose fixed $f_1,\ldots,f_s,g_1,\ldots,g_l\in A$. We ask for a $K$-algebra map $\varphi:A_{\mathbf a}\to K$ satisfying
\begin{equation}\label{eq:guards}
               \varphi(f_i)=0,\qquad \varphi(g_j)\ne0 .
\end{equation}
For heights over $K$ use the absolute logarithmic projective height, normalized by $[K:\QQ]$. Evaluation of a fixed rational expression has height $O(1+h(\mathbf a))$ on its domain by the product formula. Constants throughout may depend on the chosen algebra, guards, and field.

\begin{theorem}\label{t:finitealg}
There is a polynomial $P(\mathbf a,t)\in K[\mathbf a,t]$ such that \eqref{eq:guards} has a $K$-point exactly when $P(\mathbf a,t)=0$ has a $K$-root. Every such root yields a point by a finite list of explicit chart tests, and each allowed point can be encoded by a root. The coordinates of every allowed point and of the root chosen to encode it have heights $O(1+h(\mathbf a))$.
\end{theorem}
\begin{proof}
We first describe the operations after specialization and then explain how to perform them in finitely many charts on parameter space. In a finite commutative $K$-algebra $D$ the nilradical is exactly the radical of the pairing
\[
                      (s,t)\longmapsto\operatorname{Tr}_K(m_{st}),
\]
where $m_v$ is multiplication by $v$. To prove this, decompose into finite Artin local factors. On one factor with residue field $L$, a composition series as a module over itself has $e$ simple quotients each isomorphic to $L$. Multiplication acts on all quotients by its residue, so its trace is $e\operatorname{Tr}_{L/K}(\bar v)$. The nonzero integer $e$ is a unit in $K$, and the field trace pairing is nondegenerate for the separable extension $L/K$. This gives the stated radical on the factor, and direct products give it on $D$. Computing the kernel of the trace matrix thus recovers $D_{\rm red}$ by a quotient. This step is where characteristic zero enters.

The reduced algebra is a product of fields. Quotient by the ideal generated by the $f_i$; this deletes precisely the factors on which any $f_i$ is nonzero. In the remaining product take the image of multiplication by $g=\prod_jg_j$, using $g=1$ for an empty list. This image is the direct product of the surviving factors with $g\ne0$, with a unit which is the projector onto them. Its complementary summand is the kernel of multiplication by $g$. Projection along this kernel gives the unital homomorphism to the surviving product, so we retain the images of all the original basis vectors, including when some factors have been deleted. The zero algebra has no unital homomorphism to $K$ and is simply omitted.

All these steps require finitely many matrices of size bounded in terms of $d,s,l$. For matrices over $K[\mathbf a]$ or rational functions on an existing chart, Gaussian elimination has finitely many pivot choices. Record a nonzero pivot by the nonvanishing of its numerator and a zero pivot by its vanishing; also retain all denominators among the nonvanishing guards. On each resulting locally closed chart the reduced surviving algebra $D'$ has constant rank $r$ and a basis, multiplication table, unit, and all coordinate projections given by rational functions in $\mathbf a$. For example the ideal generated by the $f_i$ is the column span of their multiplication matrices; it needs no unbounded search for ideal combinations. Elimination applies equally to the kernel, image and quotient. No assertion of compatibility of the trace radical with arbitrary specialization is needed: it is recomputed on each specialized matrix.

Let $r>0$ and choose a chart basis $e_i$ for $D'$. For integer $b$ define $s_b=\sum_{i=1}^r b^{i-1}e_i$. The $r$ geometric characters of the product $D'$ are distinct on its basis. For a pair of characters their difference on $s_b$ is a nonzero polynomial of degree at most $r-1$. Hence among any $1+(r-1)\binom r2$ distinct integers at least one $b$ separates all characters. Its characteristic polynomial $R_b(T)=\det(T-m_{s_b})$ has nonzero discriminant. Include one branch for each $b$ guarded by that condition. On a successful branch the powers $1,s_b,\ldots,s_b^{r-1}$ form a basis, as is seen after passing to the geometric product and taking the Vandermonde determinant. Thus $D'\simeq K[T]/(R_b)$ by a specified map with specified inverse obtained from that basis. The $K$-roots of $R_b$ correspond to $K$-points and recover every original coordinate by polynomial evaluation of degree less than $r$.

There is one detail if the desired univariate polynomial is to guard failed branches without a second scalar for an inverse. For each separating $b$ also allow $s_b+1$. Its discriminant is the same and each geometric point has a nonzero value on at least one of these two choices. On a branch write the chosen monic polynomial as
\[
               R(T)=T^r+\sum_{i=1}^r (N_i/D_0)T^{r-i}
\]
with one polynomial denominator $D_0$. Include in $G$ the product of the chart's nonvanishing guards, including the separating discriminant numerator and all necessary denominators. Define
\[
               \Psi=1+\sum_{i=1}^r N_iD_0^{\,2i-1}G^i t^i.
\]
If $D_0G=0$ or $t=0$, this equals one. Otherwise $\Psi=0$ is precisely $R(1/(D_0^2Gt))=0$. Over a fixed number field there exists a nonsquare $\delta$, for example a rational prime unramified in $K$, since each valuation of that prime above itself is one. The equation $a^2-\delta b^2=0$ over $K$ forces $a=b=0$. Starting with $\Psi$, successively replace it by $\Psi^2-\delta h^2$ for each required chart equality $h=0$. This forces all equalities as well as the successful root equation. Take the product of the polynomials of the finitely many branches, using $1$ if there are none. Over a field the product vanishes just when a branch vanishes. The recorded chart expressions invert the change of variable and recover a point. Conversely first separate the characters and then shift if necessary to get a nonzero value at any prescribed point, giving an encoding.

Finally the coefficients of every specialized $R$ have height $O(1+h(\mathbf a))$. At each place the absolute value of a root of a monic polynomial is at most the maximum of $1$ and the absolute coefficient values, up to a factor depending on $r$ at archimedean places. Multiplying the logarithmic bounds with the usual normalized weights proves $h(T)=O(1+h(\mathbf a))$. The fixed reciprocal transformation and the coordinate recovery formulas preserve this order. A finite union of charts takes the maximum of finitely many constants. This proves both the height bound and the root assertion.
\end{proof}

\begin{corollary}[A small conic in every nonempty finite-algebra fibre]
Let a projective family over the parameter chart be obtained from such a finite free algebra by a fixed affine closed embedding of its finite fibres, with affine coordinate functions fixed in the algebra. If \eqref{eq:guards} holds, the corresponding rational marked conic in the square-chart construction has coefficient height $O(1+h(\mathbf a))$ over $K$. This estimate holds for every allowed point after choosing the explicit parametrization there.
\end{corollary}
\begin{proof}
The values of the coordinates have the bound of Theorem~\ref{t:finitealg}. Use $[1:w]$ for the direction and $Q=Z_0^2$. The parametrization of Lemma~\ref{l:coheight} uses fixed-degree expressions and hence the same estimate over the fixed number field. A finite morphism is proper; the given affine embedding therefore has a closed image in the relative projective bundle over the chart. Closing over a projective parameter compactification introduces no new points above the chart. The guards only specify which points are considered.
\end{proof}

There is a short direct proof of the height part when no decoding polynomial is desired. Multiplication by an affine coordinate has its own monic characteristic polynomial in the fixed basis of the original algebra. At any character its value is a root by Cayley--Hamilton. The placewise bound in the last paragraph applies immediately, including to nonreduced fibres. The longer construction explains why a single scalar suffices to encode all guard conditions and why its own height is controlled. It also explains the difference between extracting finitely many witnesses of bounded height and solving a general positive-dimensional family.

\section{Integral witnesses on a marked affine chart}\label{s:integral}
Local point tests over fields and over integer rings measure different things. Even when a fibre has a rational point, its affine model may have no integral one. To transfer an integral statement to the conic construction we specify a chart of directions and its model before compactifying. The following scheme makes the distinction uniform over the integer rings of totally real fields.

Let $K$ be a totally real number field and $A=\OO_K$. For a parameter $t$ put
\[
 g(s,r)=s(s+1)+r^2+sr
\]
and consider the quadratic equations
\begin{equation}\label{eq:int}
                 vz=1,\qquad u=vt,\qquad g(s,r)+6u^2=0 .
\end{equation}
All five unknowns belong to the specified test ring. The first equation requires a unit of that ring. Its force is different over $A$, over a completed integer ring, and over the fraction field.

\begin{lemma}[Integral zero test]\label{l:int}
For $t\in A$ the system \eqref{eq:int} has an $A$-point exactly when $t=0$. It has a $K$-point and an $\OO_{K_v}$-point at every finite place $v$ for every $t\in A$.
\end{lemma}
\begin{proof}
The identity
\[
           12g(s,r)+4=3(2r+s)^2+(3s+2)^2
\]
holds over $\ZZ$. At a real embedding of an integral solution it gives $72u^2\le4$. Hence $|u|\le1/\sqrt{18}$ at each real embedding. If $u\in A$ is nonzero, its norm is a nonzero integer; its absolute value would be at most $18^{-[K:\QQ]/2}<1$. This contradiction forces $u=0$. Since $v$ is a unit, $t=0$. At zero take $v=z=1$ and $u=s=r=0$.

Over $K$ with $t\ne0$, put
\[
      s=-24/25,\quad r=0,\quad u=2/25,\quad v=u/t,\quad z=t/u .
\]
These rational constants satisfy $s(s+1)+6u^2=0$. At a finite place with residue characteristic $p\mid6$, or when $t$ reduces to zero, put $v=z=1$, $u=t$, $r=0$. The equation $s^2+s+6t^2=0$ has simple root zero in the residue field. Hensel's lemma lifts it to the local integer ring. At every other place $2$ and $t$ are units. For $j=1,2$ the numbers $D_j=1+24j^2$ equal $25,97$ and are coprime. Choose $j$ such that $D_j$ is a unit at the place. The rational constants
\[
            s=-24j^2/D_j,\qquad r=0,\qquad u=2j/D_j
\]
are then integral, $u$ is a unit, and $s(s+1)=-6u^2$. The same choices $v=u/t$ and $z=t/u$ are local units. This proves all the local cases, including ramified places where the simple-root argument works in the complete discrete valuation ring.
\end{proof}

\begin{theorem}[Smooth integral families of prescribed solvability]\label{t:int}
For any polynomial $F(x,w_1,\ldots,w_m)$ over $A$ there is an affine family over the $x$-line whose fibre over an integral $x$ has an $A$-point exactly when $F(x,w)=0$ has an integral witness. Every such fibre has a $K$-point and integral points in all finite completions. The family is smooth over $\AA^1_A$ of relative dimension $m+2$ and has geometrically integral rational fibres in every characteristic.
\end{theorem}
\begin{proof}
Substitute $t=F(x,w)$ into \eqref{eq:int}. For a solution over $A$, apply Lemma~\ref{l:int} to the resulting value of $t$. Conversely an integral zero gives a solution by the zero branch. For a rational or local point choose $w=0$ first and use the appropriate branch of the same lemma. Thus no globally compatible choice of the individual local witnesses has been assumed.

Eliminating $z$ and $u$ gives the algebra
\[
       A[x,w,v,v^{-1},s,r]\big/
               \big(g(s,r)+6v^2F(x,w)^2\big).
\]
This is free of rank two over $A[x,w,v,v^{-1},s]$ because the defining polynomial is monic quadratic in $r$. In particular it is flat over the parameter base. To test smoothness take a geometric fibre at a point of $\AA^1_A$. If the derivative with respect to $v$ vanishes, then $6v^2F^2=0$: this term vanishes identically in characteristics two and three, and in all other characteristics $12v$ is invertible. Thus a possible singular point satisfies $g=0$. Its $s,r$ derivatives would give $2s+1+r=2r+s=0$. Substituting $s=-2r$ gives $3r=1$ and $g=3r^2-2r=-r$. Vanishing of $g$ is inconsistent with $3r=1$. Hence some relative partial derivative is a unit at each geometric point. This proves smoothness. The hypersurface in the indicated affine and multiplicative variables has relative dimension $m+2$.

For geometric rationality fix an algebraically closed residue field $k$ and the value of $x$. In characteristic three the relation is $s+(s-r)^2=0$, so $s-r$ is a free parameter and $s$, then $r$, are recovered. In every other characteristic the binary form $s^2+sr+r^2$ has distinct linear factors, as its discriminant is $-3$. This also holds in characteristic two over the algebraic closure. Invertibly change the two coordinates to those linear factors and translate them by constants to absorb the linear term $s$. The equation becomes $XY=C(w,v)$ over $k[w,v,v^{-1}]$. Before inverting $v$, the value of $C$ at $v=0$ is a nonzero constant: otherwise the affine curve $g=0$ would be isomorphic to the two crossing lines $XY=0$, whereas its derivatives have no common zero on it by the computation above. Thus $C$ is a nonzero polynomial. In the unique factorization domain $k[w,v,v^{-1},X]$ the elements $X$ and $C$ are relatively prime. The primitive linear polynomial $XY-C$ is irreducible in $Y$ by Gauss's lemma, so the quotient is a domain. Its fraction field is $k(w,v,X)$ by solving for $Y$. This proves geometric integrality and rationality in every characteristic.
\end{proof}

\subsection{An unconditional integral example}
For $A=\ZZ$, take a fixed integer polynomial verifier for a computably enumerable complete set by DPRM. Equations \eqref{eq:int} applied to that polynomial give one smooth family over $\AA^1_{\ZZ}$ with geometrically rational fibres. Every integral parameter yields a rational point and local integral points everywhere. Deciding the existence of an integral point of the affine fibre is computably enumerable complete. Rationality here is geometric rationality, over an algebraic closure of the residue field; even rationality over the fraction field would not imply the existence of an integral point in a specified model. The passage through the polynomial $F$ may create high degree. A fixed circuit for $F$ gives a quadratic presentation instead by adding one variable for each gate, with a linear or quadratic equation for its value. Those variables are uniquely eliminated over every coefficient algebra, so the smoothness and the relative dimension of the scheme are unchanged.

For a more general totally real $K$, Theorem~\ref{t:int} applies to every fixed verifier over $A$ without requiring a field-level Diophantine theorem. If one wishes to encode the \emph{ordinary} integers among $A$, a definition of $\ZZ$ inside $K$ is an additional input. For clarity, suppose a polynomial $D(x,Y)$ in $q$ witness variables over $K$ has existential projection $\ZZ$ on $K$. A recent manuscript of Ryan asserts such a definition for fixed totally real $K$ \cite{Ryan}. We give the conversion to a verifier over $A$, so the dependence on that assertion is explicit.

Clear fixed coefficient denominators. Homogenize only the witness variables using $B(x,y,b)=b^{\deg_Y D}D(x,y/b)$. To require $b\ne0$ over $A$ use a variable $d$ and four squares with
\[
                           (bd)^2=1+\sum_{i=1}^4 c_i^2.
\]
In a real embedding this forces $b\ne0$. Conversely for nonzero integral $b$, multiply $1/b$ by a nonzero ordinary integer to obtain $d\in A$, because $A$ is a full lattice in $K$. Now $bd$ is a nonzero ordinary integer. Its square minus one is a nonnegative integer and so is represented by four integer squares. Combining the two equations by
\[
          F=B(x,y,b)^2+
               \big((bd)^2-1-\textstyle\sum_i c_i^2\big)^2
\]
enforces both over $A$ using a real embedding. Every field witness has a common integral denominator and hence lifts. Conversely decoding divides by a nonzero $b$. The number of auxiliary integral variables here is $q+6$, so the relative dimension after Theorem~\ref{t:int} is $q+8$. The fibre has integral points precisely when $x\in\ZZ$, and has the stated rational and local points at each integral input.

\subsection{What the integral assertion says about marked conics}
Embed the affine verifier scheme in an affine direction chart and take its relative projective closure. On the open $Z_0=1$, take $Q=Z_0^2$. The universal spatial map over a tuple $w$ is then
\[
                        [s:t]\longmapsto[s^2:t^2:st:st w].
\]
This construction is defined over $A$ and its inverse on this chart is given by reading the coordinates of the plane at $X=T=1$, also over $A$. An $A$-point of the direction chart is therefore exactly an integral family of these embedded displayed conics in the spatial model, with the direction entirely in that chart. For the generic-fibre smooth target, after spreading out, the evaluation correspondence is valid outside finitely many primes. The theorem about integral points at \emph{all} primes was proved for the displayed affine $A$-model. On a proper compactification new integral sections can meet the boundary in the special fibres even when their generic directions are affine. Indeed a proper variety over the fraction field has extension of its points over a valuation ring in a proper model. Forgetting the chart condition would erase exactly the integrality information that \eqref{eq:int} was designed to test.

\section{Undecidable connectivity by projective lines on one hypersurface}\label{s:lines}
There is an unconditional decision-theoretic consequence of bounded-degree preservation. The inputs are marked points on a fixed hypersurface. The connecting steps are actual projective lines in its ordinary hyperplane embedding. Allowing any characteristic-zero extension field, even the algebraic closure, leaves the answer on these inputs unchanged.

\begin{theorem}[Line chains]\label{t:lines}
Fix $D\ge1$. There exist a smooth projective hypersurface $H/\QQ$ of geometric Picard rank one with ample canonical bundle, a rational point $o$, and a computable sequence $v_w$ of rational points indexed by finite words, with the following properties.
\begin{enumerate}
\item The set of $w$ for which a chain of projective lines in $H$ connects $o$ to $v_w$ is computably enumerable complete.
\item For every field extension $L/\QQ$ and every $w$, that answer also decides connectivity over $L$ by chains of images of maps $\PP^1_L\to H_L$ of hyperplane degree at most $D$. On a positive input there is already a chain of lines defined over $\QQ$, with all junctions rational.
\item There is a model outside finitely many primes for which the images of $o$ and every $v_w$ are joined by a chain of rational lines over every good residue field, including on negative inputs in characteristic zero.
\end{enumerate}
\end{theorem}

The earlier rational-chain theorem \cite{Ganz2} concerns unrestricted $R$-equivalence on a different target. Here the ambient is a single smooth hypersurface and degree one suffices for every positive connection; on negative inputs the exclusion covers every step up to the predetermined $D$. We give the group and projective constructions rather than assuming that replacing a target by a hypersurface preserves curves of unbounded degree.

\subsection{One finitely generated group of matrix actions}
Let $G=\langle x_1,\ldots,x_l\mid r_1,\ldots,r_s\rangle$ be the finitely presented group of Nies and Sorbi whose word equivalence is uniformly effectively inseparable \cite[Theorem 3.2]{NS}. We use two specific conclusions. First, its word equivalence is universal among computably enumerable equivalence relations under computable reductions. In particular its identity word set is many-one complete among c.e. sets. To see the last implication, present a c.e. set $T$ by the c.e. equivalence relation on $\mathbb N$ that equates $n+1$ to $0$ if $n\in T$ and has no other identifications except those forced by equivalence. A computable reduction into word equivalence assigns a word to each index. Take the quotient of the word for $n+1$ by that for $0$. It equals the identity in $G$ exactly when $n\in T$. The word problem is c.e. by enumerating products of conjugates of defining relators.

Second, $G$ has no nontrivial finite quotient. Indeed any such quotient gives two distinct group elements with different finite images. The inverse image of one of those images as a set of finite words is recursive: multiply the fixed generator images in the finite multiplication table. This recursive set would separate the two word-equivalence classes. Distinct classes in the cited group are even computably inseparable. Both conclusions concern this single presentation; no oracle for its word problem is used in making the input points.

Let $F$ be the free group on the displayed generators and let $\tau:F\to G$ be the quotient. In $F\times F$ form
\[
        \Gamma=\big\langle (x_i,x_i),\ (r_j,1)
                            :1\le i\le l,\ 1\le j\le s\big\rangle .
\]
The subgroup is exactly the set of pairs $(u,v)$ with $\tau(u)=\tau(v)$. One inclusion follows on generators. For the other, $(u,v)=(uv^{-1},1)(v,v)$. Conjugating $(r_j,1)$ by diagonal elements gives all the first-coordinate conjugates needed to generate $(\ker\tau,1)$. This is the fibre-product subgroup of Mikhailova \cite{Mih}. Thus
\begin{equation}\label{eq:member}
                  (w,1)\in\Gamma\quad\Longleftrightarrow\quad\tau(w)=1.
\end{equation}

We require a faithful integral matrix realization with effective coordinates. Take
\[
    U=\begin{pmatrix}1&3\\0&1\end{pmatrix},\qquad
    V=\begin{pmatrix}1&0\\3&1\end{pmatrix}.
\]
On $\PP^1(\mathbb R)$ with coordinate $z=x/y$, nonzero powers of $U$ send $|z|<1$ into $|z|>1$, since $z$ is translated by $3k$. Nonzero powers of $V$ send $|z|>1$ into $|z|<1$, because the reciprocal coordinate is translated by $3k$; infinity is included in the first region in the reciprocal argument. The ping-pong lemma implies these matrices generate a free group on $U,V$. For a direct check, cyclically reduce a purported relation. A single nonzero power is nonidentity. For a reduced mixed word one may conjugate it to begin and end with powers of the same generator by splitting a nonzero power using an integer different from zero and from its exponent. The resulting word sends the other generator's region into a disjoint region, so cannot act as the identity. This also gives freeness of the matrices themselves.

The elements $U^i V U^{-i}$ for $1\le i\le l$ freely generate a free subgroup of rank $l$. In a reduced product of their nonzero powers, first combine adjacent equal indices. Between the remaining powers of $V$ appear nonzero powers of $U$ given by differences of distinct adjacent indices, so a nonempty reduced word in $U,V$ remains. Send $x_i$ to these matrices. This gives a computable faithful embedding $\rho:F\to\mathrm{SL}_2(\ZZ)$ for the entire construction.

Use an elliptic curve $E/\QQ$ with specified point $P$ of infinite order, for instance $37\mathrm a1$ as in Section~\ref{s:elliptic}. On $A=E^8$ group the eight coordinates into four columns of two. The element $(u,v)\in F\times F$ acts by $\rho(u)$ on the first two columns and by $\rho(v)$ on the last two, using the elliptic group law for integer matrix operations. Determinant one gives algebraic automorphisms over $\QQ$. Put
\[
               b=((P,O),(O,P),(P,O),(O,P)).
\]
The orbit map at $b$ is injective on $F\times F$. Each entry of each matrix is recovered as an integer multiple of $P$ among the images of the two basis columns. Equality of such multiples is equality of their integer coefficients. This remains true after arbitrary characteristic-zero field extension, because a nonzero multiple of the rational point cannot become zero under a field embedding. The point $(w,1)b$ is computable by finitely many exact matrix and rational elliptic group operations.

\subsection{Turning each generator into a projective line}
Embed $A$ over $\QQ$ in a projective space $\PP(V)$ by a fixed very ample line bundle. Take two copies in the disjoint linear blocks of $\PP(V\oplus V)$, called left and right. Let $\mathcal G$ consist of the identity and the finitely many displayed generators of $\Gamma$ acting on $A$; one may also include their inverses. For each $g\in\mathcal G$ and each $x\in A$, join the left point $x$ and the right point $gx$ by their ordinary projective line. This is a projective family over $A$: the tautological line subbundles associated with the two point maps lie in different constant vector bundles, and the projectivization of their sum maps to $\PP(V\oplus V)$. Its proper image is closed. Take the reduced closed union $S$ of the finitely many images. The use of reduction here gives a concrete projective input for Theorem~\ref{t:stacks}; the following connectivity statements concern curves from reduced sources.

At a point with both blocks nonzero their projective directions recover the two endpoints $(x,gx)$, even if two generators happen to give that same pair. Distinct joining lines have disjoint interiors unless their two endpoint directions agree, in which case they are the same projective line. A geometric rational curve in $S$ is contained in one of the finitely many closed images by irreducibility. On the open where both coordinate blocks are nonzero, the two projected directions determine rational maps from its normalized parameter line to $A$. Each extends to a morphism on $\PP^1$ by properness of $A$ and regularity of the source curve. Both are constant: an abelian variety in characteristic zero contains no nonconstant rational curve. For example its invariant differentials generate its cotangent sheaf, whereas their pullbacks to $\PP^1$ vanish; a nonconstant map in characteristic zero is generically separable onto its curve image and would have nonzero differential. Thus the curve with a nonempty interior lies on one joining line. If its image lies entirely in the union of the two axis blocks, it lies in a copy of $A$ and is constant. This proves that every possible positive-degree step in $S$ uses a single edge of the specified bipartite graph.

The identity edges allow passage between the copies of each vertex. Starting and ending in the left block, a path produces a product of elements of $\mathcal G$ and their inverses. Conversely a generator action on a left point is achieved by its joining line to the right and the identity line back to the left. The same holds for inverse actions by going across these edges in reverse order. Consequently the left points $b$ and $(w,1)b$ are connected in $S$ precisely when $(w,1)b=h b$ for some $h\in\Gamma$, equivalently when \eqref{eq:member} holds. Even a chain with junctions in line interiors has this property: consecutive distinct lines can meet only at axis vertices, so delete repetitions of a line to read off a graph path. Over an extension, a point of the orbit of $b$ along a path still has rational coordinates, since every outgoing choice uses one of the finite rational automorphisms or its inverse. Alternatively the same equivalence follows by working over an algebraic closure from the outset.

Use Theorem~\ref{t:stacks} to embed $S$ linearly in the ambient of a smooth hypersurface preserving degree $1$ through $D$. A nonconstant map $\PP^1\to H$ in that range gives a stable map with no marks, since its automorphisms commuting with the map form a finite group. It therefore factors through $S$, after extension of scalars as well. The joining lines themselves persist on $H$. Set $o$ equal to the left image of $b$ and $v_w$ equal to that of $(w,1)b$. The previous two paragraphs prove (1) and (2). In particular there is no dependence here on an existential definition of $\ZZ$ in $\QQ$.

\subsection{Reduction of the same marked inputs}
Choose an integer $N_0$ such that the elliptic scheme, its embeddings, the finitely many automorphisms, the graph families of joining lines, the ambient linear inclusions and the containing hypersurface are defined over $\ZZ[1/N_0]$. Enlarge $N_0$ to ensure smooth reduction of the hypersurface. For the graph families their factorization through the hypersurface holds after inverting finitely many primes because it is an equality of finitely presented morphisms and equations. The section $P$ and all its integer multiples are defined at every good prime by the proper elliptic group scheme. This single choice of $N_0$ works for every input word.

Fix a good prime $p$ and let $m$ be the order of the reduced point $P$ in $E(\FF_p)$. If $m=1$ the two vertices coincide. Otherwise consider the finite matrix quotient given by $\rho$ modulo $m$, with kernel $F_m$ in $F$. Since $G$ has no nontrivial finite quotient, the image of $\ker\tau$ in $F/F_m$ is the whole group: the quotient by this normal image is both a finite group and a quotient of $G$. Therefore there is $u\in\ker\tau$ with $\rho(u)\equiv\rho(w)\bmod m$. Now $(u,1)\in\Gamma$, and its action on the reduced frame gives exactly the action of $(w,1)$. Express $(u,1)$ as a word in the generators of $\Gamma$. Its successive projective joining lines over $\FF_p$ connect the two reduced marks. The two blocks are disjoint linear spaces over the model, so the left-to-right joining curves remain actual lines even if several labels coincide. No assertion about whether there are other lines after specialization is needed for this positive connection. This proves (3).

A version over finite local test rings follows by the same argument. For an integer $s\ge1$ and good $p$, the group of sections $E(\ZZ/p^s)$ is finite, and so the reduction of $P$ has a finite order $m$. The matrix argument again gives a word in $\Gamma$ with the required effect. The two endpoints in disjoint coordinate blocks span a relative projective line over $\ZZ/p^s$, since the line subbundles from the two sections are direct summands. Reducing that chain gives a compatible chain at all lower powers of this particular $p^s$. This claim does not require one fixed word to work at every $s$ simultaneously. A single word working integrally for a negative input would contradict \eqref{eq:member}.

\subsection{Consequences for witnesses of connectivity}
There is no recursive upper bound, as a function of the word length, for the number of line steps needed on all positive inputs in this construction. Suppose such a bound existed. From the rational left anchor each axis vertex has only finitely many incident line directions, given by explicit automorphisms and inverses. Remove repetitions of the same line in a shortest chain; the remaining lines meet at vertices, and the last vertex can be compared exactly with the rational endpoint. Breadth-first enumeration to the recursive bound would decide \eqref{eq:member}. This is a proof about the finite graph branching at a reached vertex. It does not use an algorithm for deciding the existence of arbitrary rational points on higher-degree parameter varieties.

There is also a positive description of every finite search layer. If both endpoints lie in the left block, a path of $2s$ lines corresponds exactly to a product of $s$ transitions $g'^{-1}g$ with $g,g'\in\mathcal G$. Remaining at a vertex is achieved by an edge followed by its reverse. Hence the reachable left vertices with at most $2s$ lines are precisely the evaluations of this explicit finite word ball at $b$. Finite search therefore enumerates all yes instances and verifies any proposed word chain directly. The completeness of the limit and the finite-ring comparison explain how small, fully explicit local witnesses can coexist with no global terminating decision procedure.

\section{Rational lines on input hypersurfaces}\label{s:decision}
The line-scheme theorem gives a decision-problem equivalence which does not require an existential definition of the integers. Both directions are effective uniformly in the input.

\begin{theorem}\label{t:h10lines}
Over $\QQ$, testing a polynomial for a rational zero and testing a smooth projective hypersurface for a rational line are equivalent under computable many-one reductions. In the reduction to hypersurfaces one may require ample canonical bundle, geometric Picard group $\ZZ$, a supplied rational point of the hypersurface, smooth local lines everywhere, and a scheme of lines with an adelic point surviving finite étale Brauer--Manin descent and with a zero-cycle of degree one.
\end{theorem}
\begin{proof}
Take an arbitrary rational polynomial and its affine zero scheme $V$. Use Theorem~\ref{t:compact} with the base a point. It yields a projective scheme with rational points exactly when $V$ has a rational zero. Adjoin to it the three quadratic spectra, cubic spectrum and fixed projective variety $T_*$ from the proof of Theorem~\ref{t:ce}. Call the resulting disjoint projective scheme $W$. Its rational nonemptiness is unchanged, and it has the specified local, descent and zero-cycle properties by the same explicit degree and residue calculations. These additions use a fixed choice of equations independent of the input. This step invokes Poonen's example but no theorem about the definability of $\ZZ$ in $\QQ$.

Form the embedded $S=W\times\PP^1$ from Section~\ref{s:fano}, and in a disjoint coordinate block append one isolated rational point $p_0$. A line family in this disjoint union is wholly accounted for by the first component. On geometric fibres a positive-degree line cannot map to the isolated point. The complementary component is open and closed; its inverse image in any such family is therefore empty also on nonreduced test bases. Thus the line scheme is $W$ as before. A smooth hypersurface containing this enlarged $S$ has the known rational point $p_0$, regardless of the rational points of $W$.

Here is an effective way to choose its equation. Compute the ideals of the projective embeddings and their disjoint union by homogeneous elimination, and generate their sheaves in some common degree. Enumerate pairs of a degree and a rational form in the ideal, using a dovetail so that a bad low degree cannot hold up the search. Insist on degree larger than the enlarged ambient dimension plus one and on smoothness, checked over the algebraic closure by eliminating the common zeros of partial derivatives on all standard charts. On each standard Grassmannian chart represent a line by a two-row matrix with a chosen identity minor. Pull the generators and the candidate hypersurface form back to this line and form their binary coefficient ideals in the coordinate ring of the chart. Equality of these two finitely generated ideals is a Gröbner-basis membership test in both directions. The finitely many charts cover the Grassmannian. The proof of Theorem~\ref{t:fano} guarantees that some enumerated smooth member passes all the tests. Its line scheme is the prescribed $W$, and the algorithm outputs its equation and $p_0$. These are computable reductions, with no time estimate for this exhaustive selection.

For the reverse reduction, use the same identity-minor charts on the Grassmannian. Substitute the universal two-row matrix into the input homogeneous equation. The line lies in the hypersurface just when all coefficients of the resulting binary form vanish. Sum their squares on each chart to impose all equations at once over $\QQ$. Introduce a separate tuple of variables for every chart and take the product of the chart polynomials. A rational zero of this product is equivalent to a solution on at least one chart; other tuples may be set arbitrarily. Thus a rational line exists if and only if this single explicitly computable rational polynomial has a rational zero. This argument even works on hypersurfaces outside the stated smooth-input promise. Clearing fixed denominators completes either standard version of the decision problem.
\end{proof}

The theorem concerns a varying hypersurface and the existence of any rational line anywhere on it. The line-chain problem of Theorem~\ref{t:lines} fixes the hypersurface throughout and varies only a pair of marks. It has an unconditional computability lower bound from group theory. The conic fibre of Theorem~\ref{t:ce} also fixes the hypersurface in its ordinary-hypersurface version, and tests a \emph{single} fixed degree through prescribed points. There the lower bound comes from the field-level Diophantine input. All three formulations make sense together, but changing which data are part of the input changes the theorem.

\appendix
\section{Normal bundles of the realized lines}\label{s:normal}
One can check the deformation calculation in the line-scheme construction directly against the normal sequence of a line on a smooth hypersurface. It also gives a necessary shape for the normal bundles of all the lines in the construction. Let $H_d\subset\PP^N$ be a hypersurface in Theorem~\ref{t:fano}. Work over an algebraically closed extension and fix a point $w$ of its line scheme $W$ with corresponding line $L$. Write $t=\dim T_w W$ for its embedding dimension at the chosen rational geometric point.

\begin{proposition}
The normal bundle $N_{L/H_d}$ has precisely $t$ trivial summands and all its remaining summands have strictly negative degree. More explicitly
\[
                   N_{L/H_d}\simeq
           \OO_L^{\,t}\ \oplus\ \bigoplus_{j=1}^{N-2-t}\OO_L(-b_j),
 \qquad b_j\ge1,\quad \sum_j b_j=d-N+1 .
\]
In particular the ambient obstruction-space dimension is
\[
                       h^1(L,N_{L/H_d})=t+d+3-2N .
\]
\end{proposition}
\begin{proof}
Since $L,H_d,\PP^N$ are smooth along $L$, their normal bundles fit into the exact sequence
\[
 0\longrightarrow N_{L/H_d}\longrightarrow\OO_L(1)^{N-1}
                   \longrightarrow\OO_L(d)\longrightarrow0 .
\]
Surjectivity on the right follows at each point because the equation of the smooth hypersurface has a nonzero differential normal to the line on which it vanishes. The middle bundle follows from the linear equations of a line in projective space. Thus $N_{L/H_d}$ has rank $N-2$ and degree $N-1-d$. The tangent space to the Hilbert functor of lines at $L$ is $H^0(N_{L/H_d})$. One can see this by deforming its ideal modulo a square-zero parameter: to first order each generator changes by a function on $L$, compatibly with the relations, giving $\mathrm{Hom}(I_L/I_L^2,\OO_L)$. The condition of remaining a projective line imposes no additional first-order equations on an embedded line deformation in projective space, since deformations there are graphs of linear maps from its rank-two subspace to the quotient. Restricting to $H_d$ is exactly the kernel in the normal sequence. The tangent dimension is consequently $t$ by the line-scheme isomorphism.

For a fixed point $x\in L$, deformations of the line through $x$ are the sections of $N_{L/H_d}$ vanishing at $x$. Indeed evaluation of its normal displacement at $x$ must vanish, and the possible tangential displacement is absorbed by moving the chosen marked point on the line. Equivalently, in the Grassmannian chart of graphs of linear maps fixing the point means the linear map vanishes on its one-dimensional subspace. The fibre of universal pointed-line evaluation over $x$ is the fibre of the closed immersion $W\times\PP^1\hookrightarrow H_d$. At a point of its image that fibre is the reduced residue point, also when $W$ is everywhere nonreduced. Its tangent space is zero. Therefore $H^0(N_{L/H_d}(-1))=0$.

A vector bundle on a projective line splits into line bundles. The last vanishing excludes every positive-degree summand. The $t$-dimensional space of sections thus counts exactly the trivial summands; the other degrees are negative and their sum is as displayed. Finally Riemann--Roch on $\PP^1$ gives $\chi(N_{L/H_d})=2N-3-d$. Subtract this Euler characteristic from $h^0=t$ to get the assertion about $h^1$.
\end{proof}

The space $H^1(N_{L/H_d})$ is an obstruction space for embedded deformations. Its dimension need not equal the number of equations required for the actual completed local ring. For instance when $W$ is smooth the completed local ring is a power series ring although $h^1$ grows with $d$. When $W$ is a length-$l$ fat point, the normal sequence records its tangent dimension but does not determine $l$. The coefficient-ideal calculation recovers the entire ring in these two cases. This is a local way to see the information gained by determining the line scheme itself.

\section*{Acknowledgments}
OpenAI Codex assisted in developing the arguments, checking the arithmetic examples, and preparing the manuscript.


\small
\begin{thebibliography}{99}
\bibitem{AV} D. Abramovich and A. Vistoli, \href{https://arxiv.org/abs/math/9908167}{Compactifying the space of stable maps}, J. Amer. Math. Soc. 15 (2002), 27--75.
\bibitem{BF} K. Behrend and B. Fantechi, \href{https://arxiv.org/abs/alg-geom/9601010}{The intrinsic normal cone}, Invent. Math. 128 (1997), 45--88.
\bibitem{BB} M. Bhargava and A. Burungale, \href{https://arxiv.org/abs/2611.16130v2}{A Diophantine definition of $\ZZ$ in $\QQ$}, preprint, version 2 (2026).
\bibitem{deSmit} B. de Smit and R. Perlis, \href{https://arxiv.org/abs/math/9410216}{Zeta functions do not determine class numbers}, Bull. Amer. Math. Soc. 31 (1994), 213--215.
\bibitem{FP} W. Fulton and R. Pandharipande, \href{https://arxiv.org/abs/alg-geom/9608011}{Notes on stable maps and quantum cohomology}, in \emph{Algebraic Geometry, Santa Cruz 1995}, Proc. Sympos. Pure Math. 62 (1997).
\bibitem{Ganz1} D. Ganz, \href{https://hexagonmath.org/2612.00484v2}{Manin's bilinear conjecture and the decidability of map extension}, Hexagon 2612.00484, version 2 (2026).
\bibitem{Ganz2} D. Ganz, \href{https://hexagonmath.org/2612.00539v1}{Undecidable connectivity by rational curves on a fixed smooth projective variety}, Hexagon 2612.00539, version 1 (2026).
\bibitem{GKZ} I. M. Gelfand, M. M. Kapranov and A. V. Zelevinsky, \emph{Discriminants, Resultants, and Multidimensional Determinants}, Birkh\"auser, 1994.
\bibitem{Graham} P. Graham, \href{https://hexagonmath.org/2612.00556v1}{Elliptic curves with rank zero and rank one over positive proportions of cubic fields}, Hexagon 2612.00556, version 1 (2026).
\bibitem{GGE} B. Grechuk, E. Go and A. Eisenberg, \href{https://hexagonmath.org/2610.00531v2}{Long solutions to small equations}, Hexagon 2610.00531, version 2 (2026).
\bibitem{FGA} A. Grothendieck, \emph{Techniques de construction et th\'eor\`emes d'existence en g\'eom\'etrie alg\'ebrique IV. Les sch\'emas de Hilbert}, S\'eminaire Bourbaki, exp. 221 (1960--61).
\bibitem{SGA} A. Grothendieck, \emph{Cohomologie locale des faisceaux coh\'erents et th\'eor\`emes de Lefschetz locaux et globaux}, SGA 2, Exp. XII.
\bibitem{KSC} J. Koll\'ar, K. E. Smith and A. Corti, \emph{Rational and Nearly Rational Varieties}, Cambridge Studies in Advanced Mathematics 92, Cambridge University Press, 2004.
\bibitem{E37} The LMFDB Collaboration, \href{https://www.lmfdb.org/EllipticCurve/Q/37/a/1}{Elliptic curve 37.a1 over $\QQ$}, minimal equation, Mordell--Weil group, and generators; see also J. E. Cremona, \emph{Algorithms for Modular Elliptic Curves}, second edition, Cambridge University Press, 1997.
\bibitem{DPRM} Yu. V. Matiyasevich, \href{https://www.mathnet.ru/eng/im1910}{Diophantine representation of enumerable predicates}, Math. USSR-Izv. 5 (1971), 1--28.
\bibitem{Mih} K. A. Mikhailova, \href{https://www.mathnet.ru/eng/sm4223}{The occurrence problem for direct products of groups}, Mat. Sb. 70 (1966), 241--251.
\bibitem{NS} A. Nies and A. Sorbi, \href{https://cs.auckland.ac.nz/~nies/papersnew/NiesSorbi_wordproblems.pdf}{Calibrating word problems of groups via the complexity of equivalence relations}, Math. Structures Comput. Sci. 28 (2018), 457--471.
\bibitem{Pan} X. Pan, \href{https://arxiv.org/abs/1310.3448}{Spaces of conics on low degree complete intersections}, Trans. Amer. Math. Soc. 370 (2018).
\bibitem{PoonenBM} B. Poonen, \href{https://annals.math.princeton.edu/2010/171-3/p17}{Insufficiency of the Brauer--Manin obstruction applied to \'etale covers}, Ann. of Math. 171 (2010), 2157--2169.
\bibitem{Lefschetz} M. Popa, \href{https://people.math.harvard.edu/~mpopa/571/chapter1.pdf}{Lefschetz theorems}, Harvard lecture notes.
\bibitem{Reineke} M. Reineke, \href{https://arxiv.org/abs/1204.5730}{Every projective variety is a quiver Grassmannian}, Algebr. Represent. Theory 16 (2013), 1313--1314.
\bibitem{Ryan} J. Ryan, \href{https://hexagonmath.org/2612.00096v1}{Diophantine definition of the integers in every fixed totally real number field}, Hexagon 2612.00096, version 1 (2026).
\bibitem{Serre} J.-P. Serre, \emph{Topics in Galois Theory}, second edition, Research Notes in Mathematics 1, A K Peters, 2008.
\bibitem{Silverman} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second edition, Graduate Texts in Mathematics 106, Springer, 2009, Chapters IV, VII and VIII.
\bibitem{Vakil} R. Vakil, \href{https://arxiv.org/abs/math/0411469}{Murphy's law in algebraic geometry: badly-behaved deformation spaces}, Invent. Math. 164 (2006), 569--590.
\bibitem{Yu} C. Yu, \href{https://arxiv.org/abs/2610.38812}{Dimensions of Fano schemes of lines on hypersurfaces}, preprint (2026).
\end{thebibliography}
\end{document}